\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=.96in,vmargin=.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,67,103}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks,unicode]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dens}{\pi^{(k)}(r)}
\newcommand{\four}{\pi^{(4)}(r)}
\newtheorem{corollary}{Corollary}
\hypersetup{pdftitle={Parity and cubic irrationality in the uniform Tur\'an densities of stars},pdfauthor={Matthew Teschke}}
\title{Parity and cubic irrationality in the uniform Tur\'an densities of stars}
\author{Matthew Teschke}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Adding one leaf to a sufficiently large four-uniform star with a
two-vertex spine changes the algebraic degree of its density. With
$m$ leaves the $2$-uniform Tur\'an density is rational for odd $m$
and cubic irrational for even $m$. Write $r=m-1$. For odd $r\ge10^8$
a weighted palette on $r$ colors attains the irrational value. No finite
unweighted palette does, and every approximating sequence
of unweighted palettes requires a number of colors tending to infinity. We classify all
finite optimal weighted palettes avoiding the star, up to deletion of
zero-weight colors and splitting of colors, for odd $r\ge10^8$ and
even $r\ge22$.

For all $r\ge22$ the density is at most $1-6/r+15/r^2-13/r^3$,
with equality exactly for even $r$. In that case an unweighted
palette of paired colors attains the bound. More generally, for fixed
$k\ge4$ and sufficiently large even
$r$, the $(k-2)$-uniform density of the $k$-uniform star with spine
of size $k-2$ is $H_k(r)=k![z^k](2e^z-1)^{r/2}/r^k$, with the same
classification of finite optimal palettes. For odd $r$ the deficit
from $H_k(r)$ is $3\binom{k}{4}r^{-4}+O_k(r^{-5})$. Its leading
coefficient comes from a permutation obstruction on each set of four
positions.
\end{abstract}

\section{Introduction}\label{sec:intro}
Fix two vertices and join them to every pair of leaves. What happens
to the density when we add one more leaf? For sufficiently large stars
the $2$-uniform Tur\'an density passes from a rational
number to a cubic irrational and back again with each successive leaf.

Put $r=m-1$, where $m$ is the number of leaves. For odd $m$ with
$r\ge22$ the density is rational and an unweighted palette on $r$
colors realizes it. For even $m$ with $r\ge10^8$ the density has
degree three over $\mathbb Q$. A weighted palette on $r$ colors
still suffices. No finite unweighted palette attains this value.
In fact, along any sequence of unweighted palettes approaching it,
the number of colors must tend to infinity.

\paragraph{Stars and uniform density.}
Let $k\ge3$, $m=r+1\ge3$ and $q=1/r$. The \emph{spine} of
$S_m^{(k,k-2)}$ is a fixed set of $k-2$ vertices. Each edge consists of
the spine and any two of the $m$ leaves. Thus a $k$-graph avoids
this star precisely when the link of every $(k-2)$-set is
$K_m$-free. Copies need not be induced.

The uniform density asks for a lower bound on the edge count inside
every test family of the following form. For a $(k-2)$-graph $J$ write
$K_k(J)$ for the family of $k$-sets all of whose $(k-2)$-subsets belong
to $J$. The density $\pi_{k-2}(F)$
is the supremum of $d\in[0,1]$ such that for every $\mu>0$ there are
arbitrarily large $F$-free $k$-graphs $\mathcal H$ on $N$ vertices with
\[
 |E(\mathcal H)\cap K_k(J)|\ge d|K_k(J)|-\mu N^k
\]
for every $J$ on those vertices. We write
$\dens=\pi_{k-2}(S_{r+1}^{(k,k-2)})$.
This star is also called a \emph{generalized daisy}.
The ordinary Tur\'an density studied in~\cite{daisies} imposes a
global edge count in place of the inequalities for every $J$.

\paragraph{One spine vertex or two.}
For three leaves, Reiher, R\"odl and Schacht~\cite{RRS} proved
$\pi^{(k)}(2)=2^{1-k}$. With a one-vertex spine, a single formula,
$1-3q+3q^2$, covers both parities of the leaf count. Lamaison and Wu~\cite{LW}
proved it for $m\ge48$, Lin and Zhou~\cite{LZ} for $m\ge9$, and
Teschke~\cite{stars} for $4\le m\le8$. A second spine vertex changes the problem. In the palette
description below, a word now has four positions, enough for a path
of three comparisons and a fourth comparison between its ends.

The distinction between a single forbidden hypergraph and a forbidden
family is important here. King, Piga, Sales and Sch\"ulke~\cite[Theorem~1.1]{KPSS}
realize optimized palette densities, including irrational values, by
finite forbidden families of $3$-graphs. Li and Liu~\cite{LL} study
the spectrum as the forbidden family varies under general uniformity
conditions. For individual $k$-graphs, Lin, Sun, Wang and
Zhou~\cite[Theorem~1.7]{LSWZ} give a list of rational values that
belong to the spectrum. Their result is an inclusion. We use their
palette theorem~\cite[Theorem~1.4]{LSWZ} to compute the densities of
individual $4$-graphs. At each order we forbid just one specified star.
Even the rational values we obtain lie outside their list in the range
discussed in Section~\ref{sec:open}.

\paragraph{Where parity enters.}
A palette prescribes which words of colors are allowed. Its density is
the probability that independent draws form an allowed word, with all
colors equally likely in the unweighted case. Think of a failed
comparison in the paired construction as an instruction to exchange
the two colors of a pair. Three exchanges have the same effect as one,
so a path of three failures forces a fourth between its ends. With an
odd number of colors, a permutation without fixed points must have a
cycle of length at least three. On this cycle the permutation and its
inverse disagree. Figure~\ref{fig:spine} shows the smallest such
departure from pairing.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,draw=ink,text=ink,font=\small,
    dot/.style={circle,fill=ink,inner sep=0pt,minimum size=5pt},
    bond/.style={{Stealth[length=3.3pt]}-{Stealth[length=3.3pt]},line width=.65pt},
    cyclearc/.style={-{Stealth[length=3.5pt]},line width=.7pt}]
  \node at (2.45,3) {$S_{r+1}^{(4,2)}$};
  \draw[fill=ink!9,rounded corners=7pt,line width=.65pt]
    (1.31,2.54) -- (3.59,2.54) -- (3.34,.54) -- (1.56,.54) -- cycle;
  \foreach \x/\l in {1.8/a,3.1/b}{
    \node[dot] at (\x,2.14) {};
    \node[below=2pt] at (\x,2.14) {$\l$};}
  \node[anchor=east] at (1.25,2.14) {spine};
  \foreach \x/\l in {.15/1,1.98/i,2.92/j,4.75/{r+1}}{
    \node[dot] at (\x,.95) {};
    \node at (\x,.23) {$v_{\l}$};}
  \foreach \x in {1.04,3.86} \node at (\x,.95) {$\cdots$};
  \draw[ink!30] (5.65,0) -- (5.65,3.2);
  \node[anchor=west] at (6.05,2.48) {Even $r$};
  \node[anchor=west] at (6.05,.78) {Odd $r$};
  \foreach \y in {2.48,.78}{
    \foreach \x in {8.38,11.11}{
      \node[dot] (a) at (\x,\y) {};
      \node[dot] (b) at (\x+1,\y) {};
      \draw[bond] (a) -- (b);}
    \node at (10.24,\y) {$\cdots$};}
  \node[dot] (a) at (13.28,2.48) {};
  \node[dot] (b) at (14.28,2.48) {};
  \draw[bond] (a) -- (b);
  \node[dot] (u) at (13.15,.38) {};
  \node[dot] (v) at (13.78,1.39) {};
  \node[dot] (w) at (14.41,.38) {};
  \draw[cyclearc] (u) -- (v); \draw[cyclearc] (v) -- (w); \draw[cyclearc] (w) -- (u);
\end{tikzpicture}
\caption{The shaded edge consists of the spine and any two leaves.
On the right the dots represent colors. The even construction has
$r/2$ pairs. The odd construction pairs $r-3$ colors and puts the
remaining three in a cycle. Reversing the arrows changes exactly
those three images.}\label{fig:spine}
\end{figure}

\subsection{Results}
Each pair contributes one factor to the generating function below.
We use the same expression as a benchmark when the number of colors
is odd. Write $h=k-1$, $n=\binom k2$, $b=\binom k4$ and $M=kn$. Set
\[
 A(z)=2e^z-1,\qquad F_j(s)=j![z^j]A(z)^{s/2},\qquad H_k(r)=q^kF_k(r).
\]
The power is expanded at zero, with constant term one. For odd $r$
put $t=r-3$ and let $x$ be the weight of each color on the three-cycle
relative to a paired color. Define, for $x\ge0$ with $t+3x>0$,
\[
 G_{k,t}(x)=\frac{k![z^k]A(z)^{t/2}(1+3xz e^{xz})}{(t+3x)^k}.
\]

\begin{samepage}
\begin{theorem}[Parity]\label{thm:A}
Fix $k\ge4$ and put
\[
 K=\max\{n^2h(6+96M),\,2n^3M,\,8n^4M\}.
\]
For every $r\ge2K$ we have $\dens\le H_k(r)$, with equality
if and only if $r$ is even. Along the odd integers,
\[
 \dens=H_k(r)-3\binom{k}{4}q^4+O_k(q^5).
\]
\end{theorem}
\end{samepage}

For example, $2K=8{,}000{,}000$ when $k=5$. This cutoff applies to the
inequality and its equality assertion. The expansion holds as
$r\to\infty$ through odd integers with $k$ fixed.

In uniformity four we can locate the optimum exactly for large odd
orders. The three exceptional colors receive slightly less weight
than the paired colors. The equation determining that adjustment is
cubic, and the density itself retains the full algebraic degree.

\begin{theorem}[Cubic irrationality]\label{thm:B}
For every odd $r\ge10^8$ we have
\[
 \four=G_{4,r-3}(x_*),\qquad
 [\mathbb Q(G_{4,r-3}(x_*)):\mathbb Q]=3,
\]
where $s=r-5$ and $x_*\in(9/10,1)$ is the unique positive zero of
\[
 C_s(x)=3s^2+1+(-3s^2+9s+3)x-9sx^2-5x^3 .
\]
Up to a common relabeling, every maximizing label law
of Section~\ref{sec:C1} is one of the following two laws.
Let $p$ consist of one three-cycle and $(r-3)/2$ transpositions.
Use the triples
\[
 (i,p(i),p^2(i))\quad\text{for all }i,\qquad\text{or}\qquad
 (i,p(i),i)\quad\text{for all }i.
\]
Give each transposition element mass $1/(t+3x_*)$ and each
three-cycle element mass $x_* /(t+3x_*)$. Both laws attain the maximum.
After deletion of zero-weight colors, every finite optimal weighted
palette avoiding $S_{r+1}^{(4,2)}$ is a blow-up of one of these two
palettes. That is, each color may be split into copies of the same total
weight, and the allowed words are precisely the inverse images of the
original words.
\end{theorem}

\begin{corollary}\label{cor:colors}
For odd $r\ge10^8$, no finite unweighted palette avoiding $S_{r+1}^{(4,2)}$
attains $\four$, and in every sequence of unweighted palettes avoiding
$S_{r+1}^{(4,2)}$ whose densities approach $\four$, the number of colors
tends to infinity. By Theorem~\ref{thm:B}, the minimum number of
positive-weight colors in a finite optimal weighted palette is exactly $r$.
\end{corollary}
\begin{proof}
For any fixed $N$, all densities on at most $N$ equally weighted
colors belong to the finite set
$\bigcup_{n=1}^N\{j/n^4:0\le j\le n^4,\ j\in\mathbb Z\}$.
Its distance from the irrational value in Theorem~\ref{thm:B}
is positive. Since each optimal weighted palette is a blow-up of one of
the two $r$-color palettes in Theorem~\ref{thm:B}, it has at least $r$
positive-weight colors, with $r$ attained.
\end{proof}

The construction and the calculation of its degree hold for every odd
$r\ge5$. The threshold in Theorem~\ref{thm:B} enters only in proving
optimality and classifying the optimizers. A different argument gives
the sharp parity criterion for the upper bound much earlier.

\begin{theorem}[The four-uniform bound]\label{thm:C}
For every $r\ge22$,
\[
 \pi_2(S_{r+1}^{(4,2)})=\four\le H_4(r)=1-6q+15q^2-13q^3,
\]
with equality if and only if $r$ is even.
\end{theorem}

\begin{corollary}\label{cor:even}
In uniformity four, for every even $r\ge22$, every finite optimal
weighted palette avoiding $S_{r+1}^{(4,2)}$ is a blow-up of the paired
palette of Section~\ref{sec:C2}, after deletion of zero-weight colors.
In particular, every finite optimal unweighted palette avoiding
$S_{r+1}^{(4,2)}$ has a multiple of $r$ colors. The same conclusions
hold for each $k\ge4$ and every even $r\ge2K$, with $K$ as in
Theorem~\ref{thm:A}.
\end{corollary}

Theorem~\ref{thm:C} gives strictness for every odd $r\ge23$.
At $r=23$ the unrestricted optimum remains open. Among label laws
with uniform one-coordinate marginals the maximum is $H_4(r)-3q^4$
for every odd $r\ge3$ (Proposition~\ref{prop:balanced}).
For odd $r\ge5$ the only common laws attaining it are the two
forms in Theorem~\ref{thm:B} with uniform weights $1/r$
(Corollary~\ref{cor:balanced_odd}).

This restricted maximum helps explain the scale of
Figure~\ref{fig:deficit}. With uniform marginals the rescaled deficit
at odd orders is exactly three. Once the weights are free to vary,
Theorem~\ref{thm:A} still gives three in the limit. For the large
odd orders of Theorem~\ref{thm:B}, the gap between the two values
measures precisely the gain from giving each color on the three-cycle
a little less weight. It is this small adjustment that makes the
optimum irrational.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.71cm,y=.82cm,font=\small,text=ink,draw=ink,
    guide/.style={ink!26,line width=.35pt},axis/.style={ink,line width=.55pt}]
  \node at (4,3.85) {$D(r)=r^4\bigl(H_4(r)-\pi^{(4)}(r)\bigr)$};
  \foreach \y in {0,1,2,3}{
    \draw[guide] (-.6,\y) -- (8.6,\y);
    \node[left] at (-.65,\y) {$\y$};}
  \draw[axis] (-.6,3.25) -- (-.6,0) -- (8.6,0);
  \foreach \j in {0,...,8} \node at (\j,-.46) {$\j$};
  \foreach \j in {0,2,...,8} \draw[axis,fill=white] (\j,0) circle (2.2pt);
  \foreach \j in {1,3,5,7} \fill[ink] (\j,3) circle (2.3pt);
  \node at (4,-1.13) {$r=N+j$ \quad (offset $j$)};
  \begin{scope}[shift={(11.1,0)},x=1.8cm,y=1.23cm]
    \node at (2.5,2.5667) {$10^{16}\bigl(3-D(r)\bigr)$};
    \foreach \y in {0,0.5,1,1.5,2}{
      \draw[guide] (.75,\y) -- (4.25,\y);
      \node[left] at (.72,\y) {$\y$};}
    \draw[axis] (.75,2.1667) -- (.75,0) -- (4.25,0);
    \foreach \m/\y in {1/2.00000004,1.5/.88888890,2/.50000001,2.5/.32,
                       3/.22222222,3.5/.16326531,4/.125}{
      \fill[ink] (\m,\y) circle (2.3pt);
      \node at (\m,-.3067) {$\m$};}
    \node at (2.5,-.7533) {$r=jN+1$ \quad (multiplier $j$)};
  \end{scope}
\end{tikzpicture}
\caption{The rescaled deficit, with $N=10^8$. Open circles mark even
orders, where $D(r)=0$. At odd orders (filled dots) we use
$\pi^{(4)}(r)=G_{4,r-3}(x_*)$. On the left the odd values are
indistinguishable from $3$ at print resolution. The right panel
magnifies the gap below $3$ at seven odd orders. Both panels use
the exact formulas of Theorems~\ref{thm:B} and~\ref{thm:C}.}\label{fig:deficit}
\end{figure}

\subsection{Organization of the paper}
Sections~\ref{sec:C1} and~\ref{sec:C2} turn the star problem into
pairwise tests on words and count the constructions. The gaps between
spine vertices, including the two end gaps, give a digraph with
$k-1$ layers. We cap the number of colors and seek estimates independent
of the cap.

Section~\ref{sec:C3} controls conditional miss probabilities.
Section~\ref{sec:C4} groups the terms of inclusion-exclusion by their
greedy spanning forests. Near equality, matching lists across layers
gives a common set of $r$ labels (Section~\ref{sec:C5}). On four
positions, Hall's theorem reduces the cost of odd $r$ to a discrepancy
between a permutation and its inverse (Section~\ref{sec:C6}).
This proves Theorem~\ref{thm:A}.

For Theorem~\ref{thm:B}, Section~\ref{sec:A2} computes the two candidate
laws and makes the reduction to labels quantitative.
Section~\ref{sec:A5} uses the common law at all four positions to rule
out a mixture on two rows. Section~\ref{sec:A7} proves strict local optimality
at both supports, even when new triples are allowed.

Sections~\ref{sec:B2} and~\ref{sec:B5} prove Theorem~\ref{thm:C}
from $22$ onwards by comparing degree estimates at positions and in
layers. Section~\ref{sec:open} discusses the spectrum and open questions.
Appendix~\ref{app:alternate} gives a second proof of the bound from
$54$ and a limitation at $20$. Appendix~\ref{app:small} treats small
orders under additional hypotheses. Appendix~\ref{sec:splines} gives
the coefficients and a guide to the exact verifier.

\section{Palettes and the star}\label{sec:C1}
A face consisting of the spine and one leaf occurs in every edge
through that leaf. Each other face of an edge determines both its
leaves and hence occurs only once. This lets us keep just one color
per leaf and test two leaves at a time.

A $k$-palette consists of a nonempty finite set $\Omega$ of colors
and a set $\mathcal P\subseteq\Omega^k$ of allowed words. It colors
a $k$-graph $F$ if some order of $V(F)$ and some coloring of all its
$(k-1)$-sets give an allowed word on every edge. We list the faces of
an ordered edge by the omitted vertices $k,k-1,\ldots,1$.
Reversing the vertex order gives the convention in the following result.

\begin{quote}
By Lin, Sun, Wang and Zhou~\cite[Definitions~1.2--1.3 and Theorem~1.4]{LSWZ},
for $k\ge3$ the density $\pi_{k-2}(F)$ equals the supremum of
$|\mathcal P|/|\Omega|^k$ over palettes that do not color $F$.
\end{quote}

We call such a palette \emph{bad} for $F$. This is the only hypergraph
reduction we invoke. With a probability vector $w$ on the colors, the
density is the probability that independent draws $X_1,\ldots,X_k$
of law $w$ form an allowed word. For rational weights,
clone colors in proportion to their weights and take the inverse image
of $\mathcal P$. A coloring by copies projects to a coloring by the
original colors. Continuity gives the same supremum for real weights.

\subsection{A digraph with one layer per gap}
The order of the spine determines where the two shared faces occur
in a word once we know the gaps containing the leaves.
Let $R_{ij}$ denote projection onto coordinates $i,j$ in that order.
The ordered spine leaves $h$ gaps, including the two end gaps.
In gap order make one copy of $\Omega$ per gap and use the block
$R_{k-j,k+1-i}$ from gap $i$ to gap $j$ for $i\le j$.
Add the transpose in each reverse cross block. An internal block
may be directed. For $k=4$ the matrix in gap order is
\[
 \begin{pmatrix}
 R_{34}&R_{24}&R_{14}\\
 R_{24}^{\mathsf T}&R_{23}&R_{13}\\
 R_{14}^{\mathsf T}&R_{13}^{\mathsf T}&R_{12}
 \end{pmatrix}.
\]
A transitive list consists of distinct vertices with every forward
arc present. Extra arcs are allowed.

\begin{lemma}\label{lem:blocks}
The palette is bad for $S_{r+1}^{(k,k-2)}$ if and only if the
digraph has no loop and no transitive list of length $r+1$.
\end{lemma}
\begin{proof}
Give each leaf its gap and the color of the face it forms with the spine.
Two leaves in gaps $i\le j$ in leaf order occupy edge positions
$i,j+1$. The face of the earlier leaf omits the later one, and
conversely. Their two colors therefore give exactly the required
projection. A repeated gap-color vertex forces a loop, and otherwise
a coloring gives the forbidden list.

Conversely, a loop permits all leaves at that vertex. A transitive
list can be sorted by gap, preserving the order within each gap,
since all cross arcs are symmetric. In either case choose a word
extending the two prescribed colors for each leaf pair. Every
remaining face contains both leaves and occurs in just that edge,
so these choices are independent. Color unused faces arbitrarily.
\end{proof}

We may therefore optimize directly over digraphs satisfying the
conditions of the lemma and cross symmetry. Given such a digraph, take all words passing every
arc test. This can only enlarge the original palette. The projections
of the resulting words are subrelations of the prescribed blocks, so
the palette remains bad.

Number layers in reverse gap order. The test $ij$ for $i<j$ requires
an arc from $(j-1,X_i)$ to $(i,X_j)$. A \emph{miss} means that this
arc is absent. A particularly useful digraph assigns a label in $[r]$
to each layer vertex and joins precisely the pairs of different labels
in both directions. Such a graph satisfies Lemma~\ref{lem:blocks}.
A color now carries a vector $(L_1,\ldots,L_h)$, and the tests are
\begin{equation}\label{eq:label}
 L_{j-1}(X_i)\ne L_i(X_j)\qquad(1\le i<j\le k).
\end{equation}
Every probability law on $[r]^h$ occurs this way. We call it a
\emph{label law}. The labels used at a position against its neighbors
in increasing order are $L_1,\ldots,L_h$. In particular for $k=4$,
writing these as $A,B,C$, the six tests are
\begin{equation}\label{eq:A1}
 \begin{gathered}
 A_1\ne A_2,\qquad B_1\ne A_3,\qquad C_1\ne A_4,\\
 B_2\ne B_3,\qquad C_2\ne B_4,\qquad C_3\ne C_4.
 \end{gathered}
\end{equation}

\subsection{Three leaves}
The adjacent tests alone already recover the value $2^{1-k}$ from~\cite{RRS}.
Indeed, each layer on its own must already exclude transitive triples.
For an internal block $D=R_{i,i+1}$ let $u_a,v_b$ be the outgoing
mass at $a$ and incoming mass at $b$. On any arc $ab$ these
neighborhoods are disjoint, since an intersection gives a transitive
triple. Thus $\sqrt{u_av_b}\le1/2$. For nonnegative $f,g$, Cauchy gives
\[
 \sum_{ab:D_{ab}=1}w_aw_b f_a g_b
 \le\tfrac12\sum_{ab:D_{ab}=1}w_aw_b
 \frac{f_a}{\sqrt{u_a}}\frac{g_b}{\sqrt{v_b}}
 \le\tfrac12\|f\|_{2,w}\|g\|_{2,w}.
\]
We discard zero-weight colors. The probability of passing the adjacent
tests is the product of these $k-1$ operators between constant unit
functions, hence at most $2^{1-k}$. Alternating labels of two equally
likely colors in~\eqref{eq:label} admit exactly the two alternating
binary words, attaining the bound.

\section{Counting the constructions}\label{sec:C2}
We count allowed words one cycle at a time. A change of variables
removes the dependence of a comparison on the distance between the
two positions. The difference between pairing all the colors and
reserving three for a cycle then appears in a single factor of the
generating function.

Take $L_a(c)=p^{a-1}(c)$ on $[r]$, for a permutation $p$ with weights
constant on each cycle. A miss at $i<j$ means $X_j=p^{j-i-1}X_i$.
In the independent variables $Y_i=p^{-i}X_i$ it means $Y_j=p^{-1}Y_i$.
Thus the subsequence of letters from a given transposition must be
constant if the word succeeds. For a nonempty subsequence this gives
two choices. On a three-cycle the three letters cannot all occur,
since the forced orders of the pairs would be cyclic. Two distinct
letters must occur in blocks in a prescribed order. Hence on $j\ge1$
positions the count is $3+3(j-1)=3j$.
Different cycles never interfere.

A single pair contributes
$1+\sum_{j\ge1}2z^j/j!=A(z)$, and a three-cycle with relative
weight $x$ contributes $1+\sum_{j\ge1}3j(xz)^j/j!=1+3xz e^{xz}$.
With $r/2$ transpositions and uniform colors, distributing the positions
among cycles by the multinomial formula gives $H_k(r)$. We call this
the \emph{paired law}. With
$t=r-3$ paired colors of weight $1/(t+3x)$ and three cycle colors of
weight $x/(t+3x)$ it gives
\[
 G_{k,t}(x)=\frac{k![z^k]A(z)^{t/2}(1+3xz e^{xz})}{(t+3x)^k}
 =\frac{F_k(t)+\sum_{j=1}^k 3j\binom{k}{j}x^j F_{k-j}(t)}{(t+3x)^k}.
\]
Here $F_0=1$. For $t=0$ take $x>0$. In general $x\ge0$ is allowed
when the denominator is positive.

Expanding in $e^z-1$ gives the integer polynomial
\[
 F_k(s)=\sum_{j=1}^k \genfrac{\{}{\}}{0pt}{}{k}{j}\prod_{a=0}^{j-1}(s-2a),
\]
since $A(z)=1+2(e^z-1)$ and
$k![z^k](e^z-1)^j=j!\genfrac{\{}{\}}{0pt}{}{k}{j}$,
where the braces count set partitions. $F_k$ is monic and vanishes at zero.
The linear coefficient is nonzero. Indeed
$(\log A)'=1+\sum_{d\ge1}2^{-d}e^{-dz}$, so for $k\ge2$ the coefficient
of $s$ is $(-1)^{k-1}\sum_{d\ge1}d^{k-1}2^{-d-1}$. Thus $H_k$ has
degree exactly $k-1$ in $q$. For $k\ge3$ the first three terms are
$1-nq+\binom n2q^2$, also immediate from the graph expansion in Section~\ref{sec:C4}. In particular
\[
 \begin{aligned}
 H_3&=1-3q+3q^2,\\
 H_4&=1-6q+15q^2-13q^3,\\
 H_5&=1-10q+45q^2-95q^3+75q^4,\\
 H_6&=1-15q+105q^2-390q^3+735q^4-541q^5 .
\end{aligned}
\]

The first line recovers the three-uniform formula. For $k=4$ the
count on $a=r/2$ pairs is also
\[
 2a+14\cdot4\binom a2+36\cdot8\binom a3+24\cdot16\binom a4
 =r^4H_4(r).
\]
The factors $1,14,36,24$ count surjections onto the occupied pairs.

To see why the first loss occurs on four positions, compare the
three-cycle factor with the formal contribution of three paired colors.
Put $D(z)=A(z)^{3/2}-(1+3ze^z)$. Through degree three this vanishes
and $4![z^4]D=3$. Therefore
\[
 r^k(H_k-G_{k,t}(1))=k![z^k]A(z)^{t/2}D(z)
 =3b\,r^{k-4}+O_k(r^{k-5}).
\]
For $k=4,5,6$ the respective exact numerators are $3$, $15t+3$ and
$45t^2-27t+33$.

\subsection{Weight of the three-cycle}
Changing the weights recovers part of this loss. The size of the
gain is smaller by two powers of the reciprocal order. With $k$ fixed
and $t$ sufficiently large, the unique maximum of $G=G_{k,t}$ on $x\ge0$ occurs at
\[
 x_*=1-\frac{2b}{n}q^2+O_k(q^3),\qquad
 G_{k,t}(x_*)-G_{k,t}(1)=\frac{12b^2}{n}q^6+O_k(q^7).
\]
To see uniqueness, use the total weight of the three-cycle as the variable.
In $y=3x/(t+3x)$ the objective is the binomial average of
$u_j=H_{k-j}(t)c_j$ for $j=0,\ldots,k$, where $H_0=H_1=1$,
$c_0=1$, $c_j=j/3^{j-1}$ for $j\ge1$. The derivative is $k$ times
the degree $k-1$ binomial average of $u_{j+1}-u_j$. The first difference
is positive by the $1/t$ term and all later ones negative by their limits.
Indeed $u_1-u_0=(k-1)/t+O_k(t^{-2})$ and
$c_{j+1}/c_j=(j+1)/(3j)<1$ for $j\ge1$.
Dividing by $k(1-y)^{k-1}$ gives
$\sum_{j=0}^{k-1}\binom{k-1}{j}(u_{j+1}-u_j)(y/(1-y))^j$,
strictly decreasing from a positive value to $-\infty$.

To locate the maximum, first restore the formal paired factor.
Replacing the three-cycle factor by $A(xz)^{3/2}$ gives derivative zero
at $x=1$ including the denominator, since the derivative of the
modified numerator at one is
$\frac{3}{r}k![z^k]z\frac{d}{dz}A(z)^{r/2}=\frac{3k}{r}F_k(r)$.
Subtracting the
$D(xz)$ term therefore gives $G'(1)=-12bq^4+O_k(q^5)$. Expansion on bounded
$x$ gives
\[
 G_{k,t}(x)=1-n/t+[\tbinom n2+6nx-3nx^2]/t^2+O_k(t^{-3})
\]
with the same error order after up to two derivatives (finite polynomial
numerator and a binomial expansion). Thus $G''=-6nq^2+O_k(q^3)$ near
one. This brackets the unique root between $1-Cq^2$ and $1$ for any
fixed $C>2b/n$ eventually, since $G'(1-Cq^2)=(6nC-12b)q^4+O_k(q^5)$.
The mean value theorem applied to $G'$ gives the stated displacement.
Writing $d=1-x_*$, the gain is
$12bq^4d-3nq^2d^2+O_k(q^7)$ by Taylor's formula.
A fixed $x\ne1$ incurs an earlier loss $3n(x-1)^2q^2+O_k(q^3)$.

\section{Conditional miss probabilities}\label{sec:C3}
From now on $k\ge4$. In the paired construction the probability
of a miss stays the same whichever color we fix at one endpoint.
For a general palette we bound the variation of these conditional
probabilities in terms of the excess in the \emph{mean} number of
misses. We need a bound independent of the number of colors, since
we cannot assume that a finite palette attains the supremum.

\paragraph{A bound at each color.}
For any cap $N\ge r$ on the color count, choose a maximizing digraph
and law, and discard colors of zero mass. There are finitely many
digraphs to consider, and the weight simplex is compact. Let $\rho$
denote the success probability at this maximum. The uniform
construction in either parity has single-test miss probabilities $q$,
so $1-\rho\le nq$. Fix a color. The partial derivative with
respect to its weight counts each occurrence separately. It is therefore
the sum, over the $k$ positions, of the conditional probabilities of
success given that color at the indicated position. Transferring weight between any two
support colors shows that the derivative is constant there, equal to $k\rho$ by averaging. In particular
every probability $d$ of a miss conditional on either endpoint
satisfies $d\le k(1-\rho)\le Mq$, since a miss forces loss
at that position and the sum of the $k$ conditional losses is
$k(1-\rho)$.

\paragraph{The excess in the mean.}
Let $M_e$ denote the miss indicator of test $e$, $b_e$ its mean and
$E=\sum_e b_e-nq$. Use two subscripts on $b$ to denote a layer block. Write
$a_i=b_{ii}-q$, $c_{ij}=b_{ij}-q$ for $i<j$, and $A_0=\sum_i a_i$.
For all nonnegative masses the symmetric missing matrix $W$ (average of
the two orientations) has quadratic form at least $q$ times squared
total mass. Indeed the graph of forward arcs in a random order is
$K_{r+1}$-free. Its ordered edge mass is at most $1-q$ times squared
mass by merging nonadjacent vertices onto the one with larger neighbor
mass until a clique remains. Each merge preserves total mass
and cannot decrease ordered edge mass, since the merged vertices
were nonadjacent. At a clique of order at most $r$ the missing
mass is the sum of squared vertex masses, at least $q$ times
squared total mass by Cauchy. Average over orders.

Using $w$ in one, two or all layers (the last gives $2E-A_0\ge0$) yields
\[
 a_i\ge0,\quad L_{ij}=a_i+a_j+2c_{ij}\ge0,\quad
 0\le A_0\le 2E,\qquad
 \sum_{i<j}L_{ij}=2E+(h-3)A_0\le2(h-2)E.
\]
Consequently $|b_e-q|\le hE$; when $h=3$, since
$0\le L_{ij}=a_i+a_j+2c_{ij}\le2E$ and $0\le a_i+a_j\le A_0\le2E$,
we have $a_i\le2E$ and $|c_{ij}|\le E$, hence $|b_e-q|\le2E$.
Summing over all $2n$ conditional functions,
we claim
\begin{equation}\label{eq:C1}
 V=\sum_d\mathbb E(d-q)^2\le12hMqE.
\end{equation}

\emph{Within a layer.} Fix an internal direction and give the vertices
independent exponential clocks of rates $w_x$. Select a vertex if its
clock rings first among its misses, including itself.
Its selection probability is $\int_0^\infty w_x e^{-d(x)t}\,dt=w_x/d(x)$. For outgoing misses every later
selected vertex points to the earlier ones, and for incoming misses the
reverse holds. Thus at most $r$ are selected and
$\mathbb E(1/d)\le r$. Expanding gives
$\mathbb E((d-q)^2/d)=q+a_i-2q+q^2\E(1/d)\le a_i$,
hence $\E(d-q)^2\le Mq a_i$.
This sampling argument is a form of the reciprocal-degree bound
used for three-uniform stars~\cite{LW,LZ,stars}.

\emph{Between layers.} To isolate the cross terms we perturb the
weights on two layers together. On layers $i,j$ use measure $(w,w)$ and let $f=(W-qJ)1$ with $J$
the constant-one kernel. All row masses of $W$ are at most $2Mq$.
The multiplier $1-f/(2Mq)$ is nonnegative, and
$\langle f,(W-qJ)f\rangle\le2Mq\|f\|^2$ by symmetry and
$2uv\le u^2+v^2$. Apply the quadratic inequality to the multiplied
measure and expand, obtaining
\[
 0\le L_{ij}-\frac{2\|f\|^2}{2Mq}
 +\frac{\langle f,(W-qJ)f\rangle}{(2Mq)^2}
 \le L_{ij}-\frac{\|f\|^2}{2Mq}.
\]
In either layer the internal part of $f$ is the average of the two
internal deviations, with squared norm at most $Mq a_i$ in layer $i$.
Subtract the symmetrized internal deviations to recover the cross
deviations. By $(u-v)^2\le2u^2+2v^2$, the two cross deviations together cost
at most $4Mq L_{ij}+2Mq(a_i+a_j)$. With the internal sum $2MqA_0$,
this gives
\begin{equation}\label{eq:variance}
 V\le Mq\left(2hA_0+4\sum_{i<j}L_{ij}\right)
 \le(12h-16)MqE,
\end{equation}
proving \eqref{eq:C1}.

\section{A spanning-forest expansion}\label{sec:C4}
In the paired model a tree of misses determines all its letters once
we choose the letter at the root. Every extra edge then has a prescribed
status, determined by the parity of the path between its ends. We
organize inclusion-exclusion around this observation. It suffices to watch for triangles of misses and for paths of three
misses whose endpoints pass their test.

Write $p(F)=\mathbb E\prod_{e\in F}M_e$ for graphs on the positions.
Let $T$ be the sum of $p(\triangle)$ over all triangles and set
\[
 U=\sum_{C\cong C_4}\left(\frac14\sum_{e\in C}p(C-e)-p(C)\right).
\]
Thus $4U$ sums the probabilities of three-edge paths of misses with the
closing edge present in the success relation. Both $T,U$ are nonnegative.

\begin{lemma}\label{lem:forest}
At a capped maximum as in Section~\ref{sec:C3}, for $n(M+2)q\le1/2$,
\begin{equation}\label{eq:C2}
 \left|\rho-H_k(r)+E+T+U\right|\le Kq(E+T+U).
\end{equation}
\end{lemma}
\begin{proof}
We first estimate the probability of a forest of misses. Then we group
all graphs with the same greedy forest, retaining every rank in
inclusion-exclusion. This lets us bound the effect of extra edges
without estimating each graph separately.

\paragraph{Forests.} For a forest $F$ with $s\ge2$ edges,
\begin{equation}\label{eq:C3}
 |p(F)-q^s|\le shE q^{s-1}
       +\binom s2 V ((M+2)q)^{s-2}.
\end{equation}
Expand each indicator as $q+(M_e-q)$. The terms with a single centered edge give
the first summand on the right. In a term with $j\ge2$ centered edges, choose two leaf
vertices of the selected forest on distinct edges, using separate
components if necessary. Integrate them first. This gives two conditional
deviations $f,g$, possibly on the same parent. Use
$2|fg|\le f^2+g^2$. For each square prune all remaining edges toward
its vertex, or an arbitrary root in other components. Each integration
costs at most $(M+1)q$ in absolute first moment,
since $\E(|M_e-q|\mid X_i)\le d(X_i)+q$. The bound for this term
before the constant factors is $V((M+1)q)^{j-2}$. Summing and using
$\binom sj\le\binom s2\binom{s-2}{j-2}$ gives \eqref{eq:C3}.

\paragraph{Exact grouping.} Fix a total order of the $n$ edges. For a forest
$F$ let $B(F)$ consist of nonforest edges with endpoints connected in
$F$ and larger than every edge on their path. Scan the edges in increasing order,
accepting an edge whenever it creates no cycle. This procedure sends
exactly the graphs
$F\subseteq G\subseteq F\cup B(F)$ to $F$. Indeed, every rejected edge has an earlier path
of accepted edges, and conversely every extra edge in this interval
is rejected when encountered. Hence inclusion-exclusion
gives
\begin{equation}\label{eq:C4}
 \rho=\sum_{F\ \mathrm{forest}}(-1)^{|F|}
 \mathbb E\left[\prod_{e\in F}M_e\prod_{e\in B(F)}(1-M_e)\right].
\end{equation}
Let $\beta(F)=1$ if no edge of $B(F)$ has an odd-length path, and zero
otherwise. In the normalized paired model, a tree of misses forces
opposite letters across odd distances and equal letters across even
distances. Its probability is $q^{|F|}$ by leaf deletion. The reference
sum in \eqref{eq:C4} is thus $\sum_F(-1)^{|F|}\beta(F)q^{|F|}=H_k(r)$ for
every even $r$, and hence as polynomials in $q$. Equivalently, in ungrouped
inclusion-exclusion a bipartite graph contributes its sign times
$q^{\mathrm{rank}}$ and a nonbipartite graph contributes zero. Rank
means number of vertices minus number of components, including isolates.

In particular a four-cycle costs three powers of $q$. At $k=5$
the rank-three terms are $-110+15=-95$ (ten triangles excluded from
120 three-edge sets). Rank four gives $125-60+10=75$ from spanning
trees, four-cycles with a pendant edge, and copies of $K_{2,3}$.

\paragraph{Comparison.} Replace the expectation in \eqref{eq:C4} first by $\beta(F)p(F)$.
The signed sum of these replacements differs from $H_k$ by $-E$ and
a remainder of absolute value at most
\[
 n^2(6h+96hM)qE .
\]
Indeed there are at most $n^s$ forests at size $s$, and for
$z=n(M+2)q\le1/2$, the sums of $sz^{s-2}$ and $\binom s2 z^{s-2}$
over $s\ge2$ are at most $6,8$ respectively. Use \eqref{eq:C1} and \eqref{eq:C3}.

It remains to account for the edges rejected by the greedy procedure.
We average the correction over all edge orders. The replacement sum
may depend on the order, but the preceding estimate holds for each
order separately.

\smallskip
\noindent\emph{Two edges.} The correction is exactly $-T$. For each triangle the two
  smaller edges are its unique contributing path.

\smallskip
\noindent\emph{Three edges.} Temporarily ignore edges of $B(F)$ with path length two.
  The only other possibility is a path of length three and its unique
  closing edge. When the latter is largest the signed correction is
  $-p(F)+p(C)$. Averaging gives $-U$. Restoring the ignored constraints
  costs at most $MqT$ per forest, since any interference requires a
  triangle of misses and a further forest edge with a fresh vertex.

\smallskip
\noindent\emph{At least four edges.} On the event that all forest edges miss, consider the entire
  graph of misses inside each component of the forest. If there is no
  triangle and every three-edge simple path closes, each component is
  complete bipartite. Indeed a shortest odd cycle of length at least five
  could be shortened by two, and every shortest path has length at most
  two. Thus the product over $B(F)$ agrees with $\beta(F)$ unless a
  triangle or an unclosed path occurs within a component. For a given
  such event on $j=3,4$ vertices, contract these vertices in the forest
  and take a spanning forest there. This leaves $s-j+1$ required edges
  from the original forest. Indeed the contraction reduces
the vertex count by $j-1$ and preserves the number of components,
even if the event vertices did not induce a subtree. Conditional on the event vertices, prune
  toward them and toward one root in each other component. The
  probability costs at most $(Mq)^{s-j+1}$ times the event probability.
  Thus the total absolute correction per forest is at most
  $(Mq)^{s-2}T+4(Mq)^{s-3}U$.

Summing the triangle errors from size three and path errors from size
four by $nMq\le1/2$ gives $2n^3MqT+8n^4MqU$. This proves \eqref{eq:C2}.
\end{proof}

Since $K\ge n(M+2)$ we have, for $r\ge2K$,
\begin{equation}\label{eq:positive}
 H_k(r)-\rho\ge (1-Kq)(E+T+U)\ge (E+T+U)/2.
\end{equation}
Since the bound holds for every color cap, it also holds for the
supremum. The paired construction attains it in even order.

\section{Reduction to label laws}\label{sec:C5}
How can a palette with arbitrarily many colors give rise to just
$r$ labels in each layer? A full transitive list serves as a set of
representatives. The misses between two such lists almost always
match their representatives one to one, and a typical vertex misses
just the representative bearing its own label. The main difficulty
is to assign labels even to vertices of very small weight.

For a layer vertex $v$ of weight $w_v$, let $s_v$ sum its two internal
miss degrees and its $h-1$ cross miss degrees. We first isolate the
effect of changing just one copy of a color.

\begin{lemma}[Cloning]\label{lem:clone}
Suppose all conditional miss degrees are at most $Mq$ and $w_v\le q$.
Replace $v$ by a copy of another vertex $u$ of its layer, keeping
weights and all other layer vertices fixed. Write $\Delta$ for new
minus old. The new digraph is admissible if the old one was, and
\[
 \Delta\sum_e b_e=w_v\Delta s_v,\qquad
 \left|\Delta\left(\rho+\sum_e b_e\right)\right|
 \le 2^n n\,2(2M+1)(M+1)w_vq^2=O_k(w_vq^2).
\]
\end{lemma}
\begin{proof}
Copy the incoming and outgoing arcs of $u$, leaving $u,v$ nonadjacent.
A transitive list uses at most one copy and projects to an old list.
Only pairs incident to $v$ change. For the internal test the row and
column meet at the loop, whose status is unchanged. Each cross test
counts its incident pairs once. This proves the first identity.

Each new degree is at most $Mq+w_v\le(M+1)q$, by comparison with
the old degree at $u$ for the copy and at the same vertex elsewhere.
In each inclusion-exclusion term of size at least two, change one
indicator at a time. A difference requires $v$ at one endpoint and
an old or new miss, of probability at most $2w_v(2M+1)q$.
Condition on those two sampled colors. Any second test has at least
one fresh independent endpoint, hence conditional miss probability
at most $(M+1)q$ in either digraph. Bound the other factors by one
and sum over at most $2^n n$ differences.
\end{proof}

\begin{proposition}\label{prop:labels}
For fixed $k\ge4$ and all sufficiently large $r$, $\dens$ is the
maximum over probability laws on $[r]^h$ in~\eqref{eq:label}.
\end{proposition}
\begin{proof}
At a capped maximum, $0\le H_k-\rho\le O_k(q^4)$ by the constructions
of Section~\ref{sec:C2} and~\eqref{eq:positive}. Thus as $r\to\infty$
in either parity, \eqref{eq:positive} and~\eqref{eq:C1} give
\[
 E+T+U=O_k(q^4),\qquad V=O_k(q^5).
\]
We work along an arbitrary sequence of such maxima, allowing
the cap $N\ge r$ to depend on $r$. This suffices for a uniform
conclusion. If exceptional caps existed for arbitrarily large
$r$, we could choose the entire sequence from those exceptions.

\paragraph{Representative lists.} Independently sample an outgoing clock list
in each layer as in Section~\ref{sec:C3}. Its intensity $\sigma_i=w/d_i$ has total mass
between $1/(q+a_i)$ and $r$. The probability of a short list is bounded by
the expected shortfall, which is at most $r-1/(q+a_i)\le a_i/q^2=O_k(q^2)$. Also
\[
 \|\sigma_i-w/q\|_1
 \le q^{-1}\sqrt{\mathbb E[(d_i-q)^2/d_i]\ \mathbb E[1/d_i]}
 =O_k(\sqrt q).
\]
Between two lists the expected number of missing pairs is
$r+O_k(\sqrt q)$. The main term is $b_{ij}/q^2$, each linear error
is bounded by $M$ times the intensity error, and the product error
is $O_k(q)$. When both lists are full, the missing pairs contain a perfect
matching by Hall's theorem~\cite{Hall}, since a violating subset and the complement of its neighborhood
would form a transitive list longer than $r$. Subtracting $r$ times the
probability both lists are full shows the expected excess on full lists
is $o(1)$. Thus with probability $1-o(1)$ all lists are full and each
pair has exactly a perfect matching of misses. These matchings must agree. If two vertices matched to the same vertex
of the first list were adjacent, they could join the remaining $r-1$
vertices of that list. Give matched vertices a
common index from $[r]$.

For a vertex of another layer the number of misses to a full list is
at least one, since otherwise it could join that list. Averaged over vertices and the random list, the unconditional
expectation is $b_{ij}/q+O_k(q^{3/2})=1+O_k(q^{3/2})$ by the intensity
bound and degree cap. Subtracting the fullness probability bounds the
expected excess on full lists. Choose lists with all matching properties
and total exceptional weight $O_k(q^{3/2})$ summed over layers, where an
exception has more than one miss to some foreign list. This follows by
averaging on the matching event of probability $1-o(1)$.

\emph{Consistency of the indices.} Call the remaining vertices good.
A good vertex misses the same index in every list outside its layer.
Indeed, if two missed indices differed, we could replace the missed
representative in the first list by its mate in the second. This
would give $r$ compatible neighbors. Two good vertices of
the same index have no arc, using the $r-1$ remaining representatives
in a layer foreign to both (there are at least three layers).
For good masses $g_{ia}$ by index, $\sum_a g_{ia}=1-o(q)$ and
$\sum_a g_{ia}^2\le q+O_k(q^4)$, so
$\sum_a(g_{ia}-q)^2=o(q^2)$. In particular all masses are $q+o(q)$
uniformly. By Cauchy $\sum_a g_{ia}g_{ja}=q+o(q^2)$, hence the total
missing mass between good vertices of distinct indices is $o(q^2)$.
Here we sum over \emph{all ordered layer blocks}, including the
internal ones, before drawing any transversal.

\paragraph{Completing the partition.} The layer mean of $s_v$ is
$kq+O_k(q^4)$. For $w_v=o(q)$ and $s_v$ above this mean, clone a
vertex of at most mean sum at $v$. The new sum is at most the old
mean plus $kw_v$. Optimality and Lemma~\ref{lem:clone} give
$s_v\le kq+kw_v+O_k(q^2)=kq+o(q)$. This covers all
exceptions because their total mass is $o(q)$.
For a good vertex, masses in its own good index account for
$kq+o(q)$ of its sum. The exceptional mass contributes $o(q)$.
Thus an excess of at least $\epsilon q$ along a subsequence would
force $w_v=o(q)$ by the $o(q^2)$ total between distinct good indices,
again contradicting the bound.

\emph{Assigning the exceptions.} We claim that for each exceptional
$v$ there is an index at which all $k$ neighbor sets among good
vertices (one per foreign layer and two internal directions) have mass
$o(q)$ uniformly. Otherwise along a subsequence select one such set of
mass at least $\epsilon q$ at each index. Order the indices with
incoming internal neighbors before $v$ and outgoing ones after it,
placing cross neighbors arbitrarily by symmetry. Draw independently
within the chosen sets in proportion to weight. For each required
arc the numerator of its miss probability is the missing mass of
the corresponding ordered pairs, and the denominator is at least
$(\epsilon q)^2$. The numerators use disjoint pairs of indices, so
their sum is bounded by the preceding $o(q^2)$ across all blocks.
Thus the union bound is $o(1)$, giving a forbidden list. Assign $v$ the index
just found. For every vertex the assigned index now consumes at least
$kq-o(q)$ of its miss sum. Hence only $o(q)$ can be missing to good
vertices of other indices.

\emph{Completing the digraph.} Suppose two vertices of one index have
an arc. In a layer foreign to both, take their common good neighbors
at each other index. Each set has mass
$q-o(q)$ and the same union bound supplies the forbidden list with those
two vertices. Thus completing all arcs between different indices is
safe. It yields a label law of at least the maximizing density with the
same color cap. Conversely any label law is admissible. Merging
identical label vectors leaves at most $r^h$ colors, and the simplex
on $[r]^h$ is compact. Thus the supremum over caps is the label
maximum for all sufficiently large $r$. The estimates just proved
also apply to the completed maximizer by \eqref{eq:C1} and \eqref{eq:C2}.
\end{proof}

\section{The parity cost on four positions}\label{sec:C6}
The obstruction to pairing is already visible on four positions.
Follow a label around a cycle of misses and ask whether it returns to
its starting value. When each step is a bijection, the three four-cycles
compare a permutation with its inverse. A matching argument will let us
make the same comparison for distributions, even when the four
positions use different laws.

On each vertex of $K_4$ put a nonnegative tensor on the three incident edge
symbols in $[r]$, with each one-coordinate marginal the all-ones vector
(total mass $r$). Given a cycle $C$, sum the product of the participating
vertex masses subject to equality across its edges, marginalizing unused
symbols. Denote the result by $Z_C$. Equivalently, follow the cycle and
at each vertex use the pair matrix from the incoming to the outgoing
symbol. Then $Z_C$ is the trace of the product of these doubly stochastic
matrices, so $0\le Z_C\le r$.

\begin{lemma}\label{lem:four} For odd $r$,
\begin{equation}\label{eq:C5}
 \sum_{C\cong C_4}(r-Z_C)+3\sum_{\Delta\cong K_3} Z_\Delta\ \ge\ 3.
\end{equation}

\end{lemma}
\begin{proof}
\emph{Extracting permutations.} First consider a three-symbol tensor
with these marginals. If a pair
matrix $P$ has $\sum_i P_{i,p(i)}>r-1$ on some permutation, relabel
to make it the diagonal. In the matrix of masses $(i,i,j)$ the total
mass is greater than $r-1$ and row and column sums are at most one.
Its support has a perfect matching by Hall, since a deficient set of
rows $S$ would give the upper bound
$|N(S)|+r-|S|\le r-1$ on the total. Thus the tensor contains
a positive multiple of a permutation tensor (one triple at each value
in every coordinate). Subtract the largest such multiple for this
matching and renormalize the remainder if nonzero. At least one support
entry disappears each time. We have a convex decomposition into permutation
tensors and possibly a tensor for which \emph{every} pair matrix has assignment
sum at most $r-1$ on \emph{every} permutation.

We cannot weaken the strict inequality in the assignment test.
At $r=3$, using symbols $0,1,2$,
put mass $1/2$ on $000,011,101,110$ and mass one on $222$.
All marginal entries are one and each pair matrix has maximum
assignment two. A permutation tensor in this support would need
$222$ and two complementary binary triples, which are absent.

\emph{The residual case.} The left side of \eqref{eq:C5} is affine in
each of the four tensors separately.
Use their decompositions independently. If any remaining nonpermutation
type occurs, all three four-cycles have loss at least one each. Indeed
pairing its matrix with the transpose of the remaining product cannot
exceed the maximum assignment. A doubly stochastic matrix is a convex
combination of permutations by the same matching subtraction.

\emph{The permutation case.} Suppose now that all four tensors are
permutation tensors. Each vertex has $r$ states, and each edge
identifies the two sets of states by a bijection. Relabel at vertices
$2,3,4$ to make edges from vertex 1 the identity. Call the bijections
on $23,24,34$ respectively $p,u,v$, with multiplication in traversal
order. If $p$ has a fixed point then $Z_{123}\ge1$. Otherwise
the cycles $1234,1243,1324$ close at a starting state precisely
when it is fixed by $pv,uv^{-1},p^{-1}u$, respectively.
Counting moved states, the three losses sum to
\[
 d(p^{-1},v)+d(p,u)+d(u,v)\ \ge\ d(p,p^{-1})\ \ge\ 3
\]
in Hamming distance, since a derangement on an odd number of states
has a cycle of length at least three. This proves \eqref{eq:C5}. No consistency across the four
tensors is required beyond the single-symbol marginals.
\end{proof}

\begin{lemma}[Equality for label laws]\label{lem:paired}
For $k\ge4$, a label law with uniform one-coordinate marginals
and $T=U=0$ is the paired law up to relabeling. In particular $r$
is even.
\end{lemma}
\begin{proof}
\emph{Recovering the states.} Leaf deletion gives $p(C-e)=q^3$ for every four-cycle $C$ and $e\in C$.
Since every summand of $U$ is nonnegative, each scaled contraction
equals $r$. Thus every
participating pair matrix is a permutation by the maximum-assignment
bound. Every pair of coordinates occurs by choosing two neighbors of
a tuple position and adding a fourth position. Hence all labels are
permutations of the first one and we can work with $r$ equally likely
states. Each miss now specifies a bijection from one state to another.
The product about any four-cycle is identity and triangle products have
no fixed points.

\emph{Recovering the pairing.} Relabel states separately at the
positions so the bijections out of
position 1 become identity. On any three other positions we have
$d(p,u)=d(u,v)=d(v,p^{-1})=0$ by the preceding Hamming calculation. Every triangle on the nonroot vertices therefore
uses one involution, with no fixed point by the triangle condition
at the root. These involutions agree because incident edges lie in a
common such triangle, and disjoint edges are joined by a third edge. Change the root states by
that involution too so every edge uses it. In the original coordinates
the consecutive miss maps were identity, so the changes of state
$\sigma_i$ satisfy $\sigma_{i+1}=\tau\circ\sigma_i$, with $\tau$
the common involution and $\circ$ denoting ordinary composition.
Thus $\sigma_{i+2}=\sigma_i$, and $\sigma_i^{-1}\circ\tau\circ\sigma_i$
is independent of $i$. Consequently every distance-two miss
map in the original states is the \emph{same} conjugate involution $p$.
That map takes $a$ to $(L_i^{-1}\circ L_{i+1})(a)$ for the edge $i,i+2$
(using ordinary function composition), forcing $L_{i+1}=L_i\circ p$.
Taking the first label as the state now gives the paired law.
\end{proof}

In particular, equality with $H_k$ at $r\ge2K$ forces this law
among label laws by~\eqref{eq:positive}, since a maximizing law
then attains the capped optimum and $E=0$ forces uniform marginals.

\begin{proposition}[Uniform marginals in uniformity four]\label{prop:balanced}
For every odd $r\ge3$, the largest success probability of a label
law with uniform one-coordinate marginals is $H_4(r)-3q^4$.
The same maximum holds when the laws at the four positions may differ.
\end{proposition}
\begin{proof}
Every forest $F$ has probability $q^{|F|}$ by leaf deletion.
The sixteen spanning trees contribute $-16q^3$, and the three
four-cycles contribute $3q^3-U$. Each triangle has three possible
pendants, each multiplying its probability by $q$. Thus
\[
 H_4(r)-\rho
 =U+(1-3q)T+\sum_{\substack{G\subseteq K_4\\ |E(G)|=5}}p(G)-p(K_4).
\]
The final difference is at least $5p(K_4)$ and $1-3q\ge0$.

Scale the four tensors $Z_i$ to mass $r$. With $\alpha_i\in[r]^3$,
\[
 \rho=q^4\sum_{\alpha_1,\ldots,\alpha_4}
 \ind_{\{\text{all tests pass}\}}\prod_{i=1}^4 Z_i(\alpha_i).
\]
This is separately linear in the four tensors. Decompose them as in
Lemma~\ref{lem:four} and take the four convex combinations independently.
A residual tensor costs at least one in each
four-cycle, giving $U\ge3q^4$. For permutation tensors use the
vertex relabelings of that lemma. Now $U/q^4$ is the Hamming
length of the path $p^{-1},v,u,p$. If $p^2\ne1$, the endpoints
differ on at least three states. If $p^2=1$, a nonconstant closed
path has length at least four, since each nonzero step costs at
least two. Otherwise $p=u=v=p^{-1}$ has a fixed state by oddness.
Using that state at all four vertices after relabeling forces all
six misses with probability at least $q^4$. Thus even in this case
the deficit is at least $3q^4$.

The construction in Section~\ref{sec:C2} at $x=1$ attains the bound,
including $r=3$ where the value is $12/81=4/27$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:A}]
\emph{Balancing the marginals.} First let $r$ tend to infinity
through odd integers. By
Proposition~\ref{prop:labels} we may scale a maximizing label distribution to total mass
$r$. Its marginal in layer $i$ has $\ell^1$ distance at most
$r\sqrt{r a_i}=O_k(\sqrt q)$ from the all-ones vector, since on the
probability scale the internal test has miss probability $\sum_a m_i(a)^2$
for marginal $m_i$, so $a_i=\|m_i-q\ind\|_2^2$. Move mass
from surplus to deficit in one coordinate at a time, leaving the others
unchanged. The total entrywise cost is at most
$\sum_i r\sqrt{ra_i}\le\sqrt{2hr^3 E}=O_k(\sqrt q)$.

\emph{Summing the four-position obstruction.} Fix four positions.
At each of them take from the balanced tensor the three labels used
against the others, in the order specified in Section~\ref{sec:C1}. Before
balancing, a cycle on $j$ vertices has contraction exactly $p(C)/q^j$
by independence. Changing to the balanced version changes any such
contraction by $O_k(\sqrt{r^3 E})$, by telescoping the pair matrices. Each factor
changes by at most the balancing cost in entrywise sum norm and products of the other factors
have entries bounded by the product of their maximum row sums, all
$1+o(1)$. Each three-edge path has $p(F)=q^3+O_k(q^2 E)$ by \eqref{eq:C3}
and \eqref{eq:C1}. Now sum \eqref{eq:C5} once per four-set. Each triangle lies in
$k-3$ such sets. A triangle contributes $q^4 Z_\Delta=q\,p(\Delta)$ before
balancing. For a four-cycle, $q^4r=q^3$ is replaced by the mean
of its four path probabilities at cost $O_k(q^2E)$. Thus multiplying
by $q^4$ yields
\[
 U\ \ge\ 3bq^4-3(k-3)qT-O_k(q^2E+q^{5/2}\sqrt E).
\]
Since $E+T+U=O_k(q^4)$, \eqref{eq:C2} now gives
\[
 H_k-\rho\ \ge\ 3bq^4+\tfrac12 E+T-O_k(q^5).
\]
Indeed $Cq^{5/2}\sqrt E\le E/2+C^2 q^5/2$. The construction
in Section~\ref{sec:C2} gives $H_k-\rho\le3bq^4+O_k(q^5)$, so $E+T=O_k(q^5)$ at
these maximizers. This proves the stated odd expansion.

\paragraph{Strictness at the explicit cutoff.} Fix an odd $r\ge2K$ and suppose
the supremum equals $H_k$. Let the color cap grow, with $r$ now held
fixed. Along the maximizing sequence $E,T,U\to0$ by \eqref{eq:C2}. In the list
argument of Section~\ref{sec:C5}, the expected shortfall is at most $a_i/q^2\to0$,
and the intensity error is at most $\sqrt{r a_i}/q\to0$. Thus the
expected number of cross misses between lists tends to $r$, and the
expected number from a random vertex to a foreign list tends to one.
Exactly the same averaging produces matched full lists with exceptional
weight tending to zero. Good masses tend to $q$ at every index and the
missing mass between distinct good indices tends to zero. Assign arbitrary
indices to exceptions for this approximation. The miss indicators for
the resulting label laws differ from the original tests with probability
tending to zero, since they agree on equal good indices and the discrepancy
on distinct good indices has vanishing mass. Hence their
$T,U$ also tend to zero. Compactness on $[r]^h$ gives a limiting label
law with uniform marginals and $T=U=0$. For this law every triangle
contraction is zero and every four-cycle contraction is $r$ by leaf
deletion on the three-edge paths. This contradicts \eqref{eq:C5}.
\end{proof}

\section{The two laws in uniformity four}\label{sec:A2}
The two candidate laws agree on the paired colors. On the three-cycle
they differ in the last label, which changes the identity of the
four-cycle that fails to close. The count is the same at every relative
weight. We first optimize over this weight, then make the reduction
from arbitrary palettes to label laws effective at the stated cutoff.

For the proof of Theorem~\ref{thm:B} put $k=4$, $H=H_4(r)$,
$t=r-3$ and $s=t-2$. We write products of permutations in
traversal order, consistently with their row permutation matrices.
All triples refer to~\eqref{eq:A1}.

In particular, $pb$ applies $p$ first and then $b$. For odd $r\ge5$ let $p$ consist
of one three-cycle and $t/2$ transpositions, and take $b=p$ or $p^{-1}$.
The support consists of $(i,p(i),(pb)(i))$. Give each transposition label
weight $1$ and each three-cycle label weight $x$, before dividing by
$D_x=t+3x$. Call these the paired and triple blocks, with each transposition
itself a separate component.

\emph{Counting by component.} Comparisons between different
components always pass, and the three tests of a triangle can never
all fail. To see the latter, write the failures in terms of the
original indices $a,b',c,d$ in the order of the tests in \eqref{eq:A1}. We obtain
\[
 a=b',\quad p(a)=c,\quad (pb)(a)=d,\quad b'=c,\quad b(b')=d,\quad c=d.
\]
Each triangle would force a fixed point of $p$ or $b$ (they commute).
On any selected $j=1,2,3$ positions in either block of size $m=t$ or $3$,
the counts are $m,m(m-1),m(m^2-3m+3)$, respectively. Indeed one equality fixes one
of two indices and any two on three positions leave one free choice.
More generally, if all the tests of a forest fail, then any one
index in a component determines the rest of that component.
For four positions the 16 spanning trees cost $16m$ and the three four-cycles
restore $3m$ on the paired block and $2m$ on the triple block. Indeed on
the cycles in orders $1234,1243,1324$ the closure conditions are respectively
that the initial index is fixed by $pb$, that $p$ agrees with $b$, and
that $pb$ agrees with $bp$. The four-position counts are therefore
$t^4-6t^3+15t^2-13t$ and $12$. Splitting by the number of positions in
the triple block gives
\[
\begin{aligned}
 N_t(x)&=t^4-6t^3+15t^2-13t+12t(t^2-3t+3)x\\
       &\quad+36t(t-1)x^2+36tx^3+12x^4,\\
 G_{4,t}(x)&=N_t(x)/(t+3x)^4 .
\end{aligned}
\]
Thus the choice of the last label makes no difference to the
value at any $x$.

\emph{The optimal weight.} Differentiating gives
\begin{equation}\label{eq:A2}
 G_{4,t}(1)=H-3q^4,\qquad G_{4,t}'(x)=\frac{12t C_s(x)}{(t+3x)^5}.
\end{equation}

For $s\ge0$, the coefficients of $C_s$ have one sign change,
so Descartes' rule gives at most one positive root. The polynomial
is positive at $9/10$ with value
$3s^2/10+81s/100+11/200$, and equals $-1$ at $1$. Thus $9/10<x_*<1$
and $G_{4,t}$ is maximal there. We use $z_*$ for the corresponding law,
$u=1/D_x$, $v=x_*/D_x$ at $x=x_*$. The identity
\begin{equation}\label{eq:A3}
 C_s(1+y)=-1-(3s^2+9s+12)y-(9s+15)y^2-5y^3
\end{equation}
gives $1-x_*=q^2/3+O(q^3)$ by substituting $y=x_*-1$ and factoring out
$1-x_*$. Thus $u-v=q^3/3+O(q^4)$ and all three marginals have entries
$q+O(q^3)$.

\emph{The degree of the value.} We must check that evaluating the
quotient at its critical point does not lower the algebraic degree.
The argument works for every odd $r\ge5$. Any rational root in the translated variable in \eqref{eq:A3} belongs to
$\{\pm1,\pm1/5\}$. In the original variable these are $0,2,4/5,6/5$.
None is a root, by the value at zero and the location and uniqueness of
the positive root. Hence the cubic is irreducible. If $\lambda=G_{4,t}(x_*)$
were rational, $N_t(x)-\lambda(t+3x)^4$ would vanish at $x_*$ together with
its derivative by \eqref{eq:A2}. The polynomial is nonzero since $G_{4,t}'(1)=-12t/(t+3)^5\ne0$.
The irreducible cubic would divide it twice, by separability in characteristic
zero, contradicting degree at most four. The tower law in $\mathbb Q(x_*)$
now gives degree three.

\subsection{The quartic with the triangle terms removed}\label{sec:A3}
Neither candidate admits a triangle of misses. We can therefore
discard the terms involving triangles without losing equality at either
candidate, provided we control their net sign. We keep the three
four-cycle probabilities separate, since the two candidates differ
on them. Retain the notation $E,V$ of Section~\ref{sec:C3}.

At a capped maximum with odd $r\ge5$ we have $\rho\ge H-3q^4$
and $d\le24q$. Since $h=3$, we have $\sum_{i<j}L_{ij}=2E$,
$0\le L_{ij}\le2E$ and $0\le a_i+a_j\le2E$, giving $a_i\le2E$,
$|c_{ij}|\le E$, hence $|b_e-q|\le2E$; moreover~\eqref{eq:variance} yields
\begin{equation}\label{eq:A4}
 V\le480qE.
\end{equation}
Recall that $p(J)$ denotes the probability that all tests of $J$ fail.
Let $F$ denote inclusion-exclusion retaining the empty set, every forest
and the three four-cycles. If $m$ bounds all conditional failures, then
\begin{equation}\label{eq:A5}
 \rho\le F-(1-3m)\sum_{\Delta}p(\Delta),
\end{equation}
where $\Delta$ ranges over triangles. Indeed the four-edge sets other than cycles
are triangles with one of three pendants, each costing at most $m$ times
the triangle probability by conditioning. The five-edge terms are negative
and together dominate the positive six-edge term since each of the six
contains the all-failure event.

For any spanning tree $T'$,
\begin{equation}\label{eq:A6}
 |p(T')-q^3|\le6q^2 E+26qV.
\end{equation}
Take its middle edge $e$ (any edge in a star) and condition on its endpoints.
The expression is $\mathbb E[M_e(q+f)(q+g)]$ with the other two conditional
deviations $f,g$ evaluated at their attachment vertices. The constant and
mean terms are $q^3+q^2\sum_{j\in T'}(b_j-q)$. Each remaining linear
term costs at most $qV$ by conditioning at its attachment and applying
Cauchy. Finally $|\mathbb E M_efg|\le\mathbb E M_e(f^2+g^2)/2\le24qV$.

\subsection{An effective reduction to label laws}\label{sec:effective}
For the rest of the proof of Theorem~\ref{thm:B} fix an odd
$r\ge10^8$. We use unnormalized units throughout this proof,
so $E=\sum_e b_e-6q$, and $T,U$ are the probabilities summed in
Section~\ref{sec:C4}. We repeat the argument of Section~\ref{sec:C5} with explicit
estimates, without invoking its asymptotic conclusion. The two
transversals there both use the same bound on the total mass of
missing pairs between distinct good indices.

\paragraph{Initial bounds.}
Here $M=24$ and $K=\max\{249480,10368,248832\}=249480$.
Since $Kq<1/2$, for every cap $N\ge r$, the candidate at $x=1$ and
\eqref{eq:positive} give at a capped maximum
\begin{equation}\label{eq:A7}
 \begin{gathered}
 E+T+U\le\frac{3q^4}{1-Kq}\le6q^4,\qquad |b_e-q|\le2E\le12q^4,\\
 V\le480qE\le2880q^5,\qquad d\le24q .
 \end{gathered}
\end{equation}
The last two estimates follow from \eqref{eq:A4} and the
conditional bound of Section~\ref{sec:C3}.

\paragraph{Representative lists.}
Use the three independent lists of Section~\ref{sec:C5}. In layer $i$
the shortfall probability and the intensity error are bounded by
\[
 a_i/q^2\le12q^2,\qquad
 \|\sigma_i-w/q\|_1\le\sqrt{ra_i}/q\le4\sqrt q .
\]
For two lists, expand the product of their intensities about $w/q$.
The expected number of missing pairs is at most
\[
 r+12q^2+2\cdot24\cdot4\sqrt q+16q .
\]
When both lists are full, Hall's theorem makes the excess over $r$
a nonnegative integer. To bound the expectation of this excess,
taken as zero unless both lists are full, subtract $r$ times the
probability that both are full. This adds at most $24q$ to the error, leaving at most
$220\sqrt q$. Thus the probability of full lists with exactly the
consistent matchings of Section~\ref{sec:C5} is at least
$1-36q^2-660\sqrt q>1/2$.

For a random vertex in layer $j$ and the independent clock list in a
foreign layer $i$, let $d$ be the outgoing internal miss degree and $c$
the conditional miss degree to layer $j$, both functions of the color in
layer $i$. By cross-block symmetry, the expected number of misses from
the random vertex in layer $j$ to the list in layer $i$ is
$\mathbb E[c/d]$. Expanding $1/d=1/q-(d-q)/q^2+(d-q)^2/(dq^2)$
before taking absolute values and writing $a_i=\mathbb E d-q$ gives the
exact identity
\[
 \mathbb E\frac{c}{d}=\frac{b_{ij}}{q}+
 \frac{\mathbb E[c(d-q)^2/d]-qa_i-\mathbb E[(c-q)(d-q)]}{q^2}.
\]
By the clock inequality of Section~\ref{sec:C3},
$\mathbb E[(d-q)^2/d]\le a_i$. Since $c\le24q$, $a_i\le12q^4$,
$a_i\ge0$, and $c,d$ are distinct terms of $V$ so that
$|\mathbb E[(c-q)(d-q)]|\le V/2\le1440q^5$, the right-hand side is at
most $1+(12+288+1440)q^3=1+1740q^3$. Subtracting the fullness
probability $1-12q^2$ leaves expected excess on full lists at most
$12q^2+1740q^3<13q^2$. Summing over six ordered layer pairs and
conditioning on the matching event costs a factor at most $6\cdot2$.
Since $12\cdot13=156<160$, choose matched full lists with total
exceptional weight $\sum_i e_i\le160q^2$. The good vertices have
consistent indices and no arcs within an index.

Let $g_i=(g_{ia})_{a=1}^r$ record good masses by index, where
$e_i=1-\sum_a g_{ia}$. Since $\sum_a g_{ia}^2\le b_{ii}$,
\[
 \|g_i-q\ind\|_2^2\le12q^4+2qe_i\le330q^3,
 \qquad |g_{ia}-q|\le19q^{3/2}.
\]
Subtracting $\langle g_i,g_j\rangle$ from $b_{ij}$ and using Cauchy
bounds the missing mass on distinct good indices in any ordered block
by $12q^4+q(e_i+e_j)+330q^3\le660q^3$.
Summing over all nine ordered blocks, including the three internal
ones, gives a single bound $6000q^3$ for use in both transversals.

\paragraph{A uniform bound on the miss sum.}
We use cloning for light vertices and the total error just obtained
for heavier ones. Split the vertices at weight $q/50$. The layer mean of $s_v$ is at most
$4q+48q^4$. If $w_v\le q/50$ and $s_v$ exceeds the mean, clone at $v$ a
vertex of at most mean sum. The new sum is at most the old mean plus
$4w_v$. In Lemma~\ref{lem:clone} the new degrees are at most $25q$ and
a test changes with probability at most $2(24+25)w_vq=98w_vq$, giving
error coefficient $64\cdot6\cdot98\cdot25=940800$. By optimality
($\Delta\rho\le0$),
\[
 s_v/q\le4+48q^3+4/50+940800q<4.09.
\]
Every vertex with $w_v>q/50$ is good since $160q^2<q/50$. Its own good
index costs at most $4(q+19q^{3/2})$ and exceptions at most $4\cdot160q^2$.
For the remaining good indices, charge each missing pair in the ordered
sum above at most twice for the two directions, dividing by $w_v>q/50$.
Thus every heavier vertex also satisfies
\[
 s_v/q\le4+76\sqrt q+640q+2\cdot6000\cdot50q<4.09.
\]

\paragraph{Assignment and completion.}
For an exceptional vertex some index has all four good neighbor sets of
mass at most $q/50$. Otherwise choose one larger set per index and draw
and order the transversal as in Section~\ref{sec:C5}. Its failure
probability is at most $6000q^3/(q/50)^2=6000\cdot50^2 q\le0.15<1$,
giving a forbidden list. Assign the index just found. At every vertex
the assigned index now accounts for at least
$(4-76\sqrt q-4/50)q>3.91q$ in the miss sum, leaving less than
$(4.09-3.91)q=0.18q$ for other good indices.

If two vertices of the same index had an arc, in a layer foreign to both
their common good neighbors at each other index would have mass at least
$(1-19\sqrt q-0.36)q>q/2$. The second transversal fails with probability
at most $6000q^3/(q/2)^2=24000q<1$, again giving a forbidden list.
Completing all arcs between different indices therefore preserves
admissibility. It yields a maximizing label law for that cap after
merging equal label triples. In particular cap $r^3$ realizes the
unrestricted supremum, no larger cap improves it, and \eqref{eq:A7}
holds for every maximizing label law.

\section{Stability on four positions}\label{sec:A5}
Lemma~\ref{lem:four} allows four different tensors. Here all four
positions use the same law, so the three pair marginals must come
from a single tensor. Near equality, the cycle losses leave two
possibilities for a pair matrix. Either it is close to a permutation,
or two of its rows nearly divide their mass equally between the same
two columns. The common tensor will rule out the second possibility.

Let $Z\ge0$ on $[r]^3$ have all one-coordinate marginals equal to the
all-ones vector. Let $P,Q,R$ be its $AB,BC,AC$ marginals, which are doubly
stochastic. With Frobenius inner products set
\[
 L_1=r-\langle PQ,R^2\rangle,\quad L_2=r-\langle PR,RQ\rangle,\quad
 L_3=r-\langle PQ,QP\rangle,\qquad L=L_1+L_2+L_3 .
\]
Let $\eta=\max_i\max(P_{ii},Q_{ii})$. To read the first loss,
start with the common symbol of test $12$ in a cycle of misses and
follow it to test $34$ along either side of the cycle. The two routes
give $PQ$ and $R^2$, as in Figure~\ref{fig:support}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=ink,draw=ink,
    route/.style={-{Stealth[length=4pt]},line width=.65pt},
    symbol/.style={draw=ink,circle,inner sep=2pt,fill=ink!5,font=\small}]
  \node at (2.32,4.1) {One triple per row};
  \node at (7.12,4.1) {Two split rows};
  \node at (12.31,4.1) {A four-cycle of misses};
  \draw[ink!30] (4.88,.05) -- (4.88,4.34);
  \draw[ink!30] (9.33,.05) -- (9.33,4.34);
  \foreach \x/\l in {.53/A,1.48/B,2.43/C,3.78/{\mathrm{weight}}}
    \node at (\x,3.45) {$\l$};
  \fill[ink!6] (.05,2.21) rectangle (4.54,3.19);
  \fill[ink!15] (.05,.10) rectangle (4.54,1.57);
  \foreach \y/\a/\b/\c/\w in {2.94/i/j/i/u,2.46/j/i/j/u,
      1.32/a/b/c/v,.84/b/c/a/v,.36/c/a/b/v}{
    \node at (.53,\y) {$\a$}; \node at (1.48,\y) {$\b$};
    \node at (2.43,\y) {$\c$}; \node at (3.78,\y) {$\w$};}
  \node at (2.28,1.93) {$\cdots$};
  \node at (7.12,3.41) {$P$ on $I\times J$};
  \fill[ink!12] (6.08,1) rectangle (8.16,2.86);
  \draw[ink!65] (6.08,1) rectangle (8.16,2.86)
    (7.12,1) -- (7.12,2.86) (6.08,1.93) -- (8.16,1.93);
  \foreach \x in {6.6,7.64} \foreach \y in {1.465,2.395}
    \node at (\x,\y) {$\tfrac12$};
  \node at (7.12,.38) {$I\cap J=\varnothing$};
  \node[symbol] (s) at (10.24,2) {$12$};
  \node[symbol] (t) at (14.38,2) {$34$};
  \node[symbol] (h) at (12.31,3.36) {$23$};
  \node[symbol] (l) at (12.31,.64) {$14$};
  \draw[route] (s) -- node[above left=0pt] {$P$} (h);
  \draw[route] (h) -- node[above right=0pt] {$Q$} (t);
  \draw[route] (s) -- node[below left=0pt] {$R$} (l);
  \draw[route] (l) -- node[below right=0pt] {$R$} (t);
\end{tikzpicture}
\caption{On the left, one of the two optimal supports of
Theorem~\ref{thm:B}. One pair represents the $r-3$ paired rows of
weight $u$, and the last three rows have weight $v=x_*u$.
The middle panel shows the hypothetical split in the balanced
equality case. On the right, the nodes name tests, and each step uses the
position common to the two tests. Starting in $I$, the upper route would end in $J$ and the lower
route outside $J$. This would force too large a cycle loss.}\label{fig:support}
\end{figure}

\begin{lemma}\label{lem:coupled}
For odd $r$ we have $L\ge3-6\eta$.
\end{lemma}

The common tensor is essential. Taking $P=Q=R=p$ for a derangement $p$
gives $L=0$ with $\eta=0$, but the first two marginals force $R=p^2$.
\begin{proof}
\emph{Distance from a permutation.} For a doubly stochastic matrix $U$ put
$\delta(U)=r-\max_d\langle U,d\rangle$ over permutation matrices $d$.
Every doubly stochastic matrix is a convex combination of permutations.
Indeed equal row and column sums give Hall's condition on the support,
and subtracting the smallest entry along a perfect matching removes at
least one positive entry while preserving equal sums. Repeat until zero.
Thus $\langle U,W\rangle\le r-\delta(U)$ for any doubly stochastic $W$.
In a trace we can isolate any factor, transposing it as needed. The remaining product is doubly stochastic. In particular each
$L_i\ge\max(x,y)$ for $x=\delta(P),y=\delta(Q)$, and
$r-\|P\|_F^2\ge x$.

\emph{Separating the permutation part.} Take nearest permutations
$p,b$ for $P,Q$. After aligning $p$ to the
diagonal, write $e_i=1-P_{i,p(i)}$. Each $e_i\le x/2$ since an equal
off-diagonal mass must enter the corresponding column from other rows.
If $0<x<1$, then
\[
 P=(1-x)p+xP'
\]
with $P'$ doubly stochastic and $P'_{i,p(i)}=1-e_i/x\ge1/2$. This is a
row maximum for every $i$, so $\delta(P')=1$. Omit the residual if $x=0$.
Use the same decomposition for $Q$.

If either error is at least one the claimed bound already holds.
Otherwise set $a=(1-x)(1-y)$ and $D=L_1(p,b,R)+L_2(p,b,R)$.
Expand independently at every occurrence, including the repeated
occurrences in $L_3$. Every term containing any residual has loss at least
one by the isolated-factor argument. The weights of the residual-free
terms are $a^2$ in $L_3$ and $a$ in each other loss. Hence
\begin{equation}\label{eq:A9}
 L_3\ge1-a^2,\qquad L_1+L_2\ge2(1-a)+aD.
\end{equation}

\paragraph{Symmetrization.} Let $X=p^{\mathsf T}R$. Substituting $R=pX$ and
using invariance of trace under transposition and cyclic rotation gives
\[
 2r-D=\langle X+X^{\mathsf T},pXb^{\mathsf T}\rangle.
\]
Indeed the two inner products on the left become
$\operatorname{tr}(b^{\mathsf T}XpX)$ and
$\operatorname{tr}(X^{\mathsf T}p^{\mathsf T}Xb)$, respectively.
For $j=p^{-1}(i)$,
\[
 X_{ii}=R_{ji}\le 1-P_{ji}+Q_{ii}\le x/2+\eta,
\]
by splitting the mass at $A=j,C=i$ according as $B\ne i$ or $B=i$.

For a permutation $d$ the deficit $2r-\langle X+X^{\mathsf T},d\rangle$
is the sum over $i$ of $2-X_{i,d(i)}-X_{i,d^{-1}(i)}$.
A cycle of length at least three costs at least its length. If there are
only fixed points and transpositions, odd order gives an odd number of
fixed points. Three or more cost at least $3(2-x-2\eta)$ by the diagonal bound
on any three of them.
With just one fixed point $i$, it costs $2(1-X_{ii})$ and the transpositions
cost at least $2\sum_{j\ne i}X_{ji}=2(1-X_{ii})$ in addition.
Thus the three cases give lower bounds $3$, $6-3x-6\eta$ and
$4-2x-4\eta$. By the permutation decomposition of $pXb^{\mathsf T}$
and~\eqref{eq:A9},
\begin{equation}\label{eq:A10}
 D\ge\min(3,4-2x)-6\eta,\qquad
 L\ge3+a[\min(1,2-2x)-a]-6a\eta .
\end{equation}
Here $a\le1-x$, so the bracket is nonnegative. This proves the bound.
\end{proof}

\subsection{Bounding the cycle loss and diagonal}\label{sec:A6}
We now compare the balanced tensor with the original optimizer.
Balancing changes the cycle contractions, whereas the excess and the
triangle penalty in the original law control how much this change
can cost.

Take a maximizing label law $z$ as in Section~\ref{sec:effective}, and
write $X=E/q^4$, $Y=T/q^4$ in the unnormalized convention of
\eqref{eq:A7}, so that $X+Y\le6$. For each marginal $m_i$ we have
$\|m_i-q\ind\|_2^2=b_{ii}-q\le12q^4$, so every marginal entry differs
from $q$ by at most $4q^2$. Scale $z$ by $1/q$ and balance its
marginals as in Section~\ref{sec:C6}, obtaining $Z$ at entrywise
$\ell^1$ cost
\[
 B\le\sqrt{6E/q^3}=\sqrt{6qX}\le6\sqrt q .
\]
Write $\widehat P,\widehat Q$ for the scaled $AB,BC$ pair matrices
before balancing.

\emph{An upper bound on the cycle loss.} Retain the three four-cycles
and the triangle penalty in the quartic \eqref{eq:A5}. Expand the
fifteen two-edge probabilities around $q$. Each of the six edges
participates in five pairs, so the constant and linear terms sum to $15q^2+5qE$. Each of the twelve
incident pairs contributes a centered product of conditional degrees
bounded by half the sum of the two mean squares (charging each of the
twelve incidences twice, for total at most $V$), and each of the three
disjoint pairs contributes a product of mean deviations bounded by half
the sum of their squares and hence by Jensen to at most $V/2$ in total
(in fact $V/4$ on averaging endpoints). Hence the fifteen two-edge
probabilities sum to at most $15q^2+5qE+5V/2$. By \eqref{eq:A4} and
\eqref{eq:A6}, each of the sixteen spanning trees differs from $q^3$ by
at most $(6+26\cdot480)q^2E=12486q^2E$.

The three four-cycle failure probabilities divided by $q^4$ are exactly
the inner products defining $L_i$ before balancing, in the orders of
Section~\ref{sec:A2}. For example the first uses
$R(a,d)P(a,b)Q(b,c)R(d,c)$ summed over all indices; for the second and
third, the products are $P(a,b)R(b,d)R(a,c)Q(c,d)$ and
$P(a,b)Q(b,d)Q(a,c)P(c,d)$, respectively. Every row or column sum before
or after balancing is at most $1+4q$, so telescoping the three
four-factor contractions costs at most $12B(1+4q)^3\le13B$. Thus the
three four-cycle probabilities sum to at most $q^4(3r-L+13B)$.

Substitute these bounds into \eqref{eq:A5} with $m=24q$ and
$V\le480qE$. The terms independent of $E,T,L,B$ sum to
$1-6q+15q^2-16q^3+3rq^4=H$. Since $5+(5/2)\cdot480=1205$,
\[
 \rho\le H-\bigl(1-1205q-16\cdot12486q^2\bigr)E-(1-72q)T+q^4(13B-L).
\]
At $q\le10^{-8}$, both coefficients of loss exceed $0.99$. Since
$\rho\ge H-3q^4$, dividing by $q^4$ and maximizing
$13\sqrt{6qX}-0.99X$ gives
\begin{equation}\label{eq:A11}
 L\le3+13B-0.99(X+Y)\le3+\frac{6\cdot13^2}{4\cdot0.99}q<3+257q.
\end{equation}
Let $x=\delta(P)$ and $y=\delta(Q)$ as in Lemma~\ref{lem:coupled}.
Reversing the three coordinates and four positions together exchanges
$(P,Q,R)$ with $(Q^{\mathsf T},P^{\mathsf T},R^{\mathsf T})$ and
preserves each $L_i$ as well as $E,T,B$. Assume $x\ge y$ after this
joint reversal. Since each $L_i\ge x$, \eqref{eq:A11} gives
$x\le L/3<1.001$.

\emph{The diagonal bound.} Each matched entry $P_{i,p(i)}$ or $Q_{i,b(i)}$
is at least $1-x/2$ by the column argument in Lemma~\ref{lem:coupled}.
Undoing balancing loses at most $B\le6\sqrt q$ entrywise, so each
corresponding raw entry exceeds $1-1.001/2-6\sqrt q>0.49$.
By~\eqref{eq:A1}, triangle $123$ requires $A_1=A_2=i$, $B_1=A_3=j$,
and $B_2=B_3=k$, so its scaled contraction is
$p(\Delta_{123})/q^3=\sum_{i,j,k}\widehat P_{ij}\widehat P_{ik}\widehat P_{jk}$.
Taking $j=i$ and $k=p(i)$ gives
$\widehat P_{ii}\widehat P_{i,p(i)}^2\le p(\Delta_{123})/q^3\le T/q^3=qY$.
By the same calculation on triangle $234$ for $\widehat Q$ (using its
matched entry $b(i)$), since $5\cdot0.49^2>1$, both raw diagonals are at
most $5qY$. Adding the balancing cost gives $\eta\le B+5qY$.

For every $0\le a\le1$, combining $\eta\le B+5qY$ with~\eqref{eq:A11}
and $B\le\sqrt{6qX}$ yields
\begin{equation}\label{eq:A11b}
 L+6a\eta\le3+19\sqrt{6qX}-0.99X-(0.99-30q)Y
 \le3+\frac{6\cdot19^2}{4\cdot0.99}q<3+548q,
\end{equation}
since $0.99-30q>0$. At $a=1$, Lemma~\ref{lem:coupled} bounds the left
side below by $3$, whence $0.99X\le19\sqrt{6qX}$, so
$B\le\sqrt{6qX}\le(114/0.99)q<116q$. Therefore
\[
 \eta\le116q+30q<2\cdot10^{-6}.
\]

\subsection{Rounding and the two exceptional rows}\label{sec:round}
Keep $x\ge y$ as above. We first use the strict part of the
symmetrization bound to exclude the intermediate range of assignment
errors. If $10^{-5}\le x\le0.98$, apply \eqref{eq:A10}
and \eqref{eq:A11b} with $a=(1-x)(1-y)$. For $10^{-5}\le x\le1/2$, we
have $1/4\le a\le1-10^{-5}$, so concavity gives
$a(1-a)\ge10^{-5}(1-10^{-5})>548q$. For $1/2\le x\le0.98$, we have
$a\ge(1-x)^2$ and $2-2x-a=(1-x)(1+y)\ge1-x$, so
$a(2-2x-a)\ge0.02^3>548q$. Both contradict~\eqref{eq:A11b}.

\paragraph{Concentration on two rows.}
Near the remaining boundary, almost all the assignment error must be
concentrated on two rows. To see this, suppose $0.98\le x<1.001$. If $x<1$, equations \eqref{eq:A9} and
\eqref{eq:A10} give $L_1+L_2\ge2(1-a)+a(4-2x-6\eta)\ge2-6a\eta$ with
$a=(1-x)(1-y)$; if $x\ge1$, take $a=0$ and use $L_1,L_2\ge x\ge1$.
In either case \eqref{eq:A11} and \eqref{eq:A11b} give
\[
 L_3\le1+548q<1.00001,\qquad L_1\le L-2x<1.041.
\]
Doubly stochastic matrices are Euclidean contractions by Jensen, so
$\langle PQ,QP\rangle\le\|PQ\|_F\|QP\|_F\le\|P\|_F^2$, giving
$u_P:=r-\|P\|_F^2\le L_3$. For a nearest permutation $p$ recall that
$e_i=1-P_{i,p(i)}\le x/2$ and $\sum_i e_i=x$. Expanding the norm gives
\begin{equation}\label{eq:uP}
 \begin{aligned}
 0\le\sum_i e_i(x-2e_i)
 \le\sum_i e_i(x-2e_i)+\sum_i\left(e_i^2-\sum_{j\ne p(i)}P_{ij}^2\right)
 &=u_P-2x+x^2\\
 &=u_P-1+(x-1)^2<0.00041.
 \end{aligned}
\end{equation}
In particular $u_P\ge1-(x-1)^2\ge0.9996$. Each row with $e_i\le x/3$
contributes at least $xe_i/3$, so these rows have total error below
$3\cdot0.00041/0.98<0.002$. Exactly two rows remain. Three would exceed
$x$ in total, and one would leave at least $x/2>0.002$. Call their
index set $I$ and put $J=p(I)$. Write $P(I,J)$ for a block sum. By
column balance, $P(I,J^c)=P(I^c,J)<0.002$. On $I$ each error lies
between $x/2-0.002$ and $x/2$; hence the matched entry lies between
$1-1.001/2>0.499$ and $1-0.98/2+0.002=0.512$, and the other entry in
$J$ is at least $1-0.512-0.002=0.486>\eta$ and at most $x/2<0.512$.
In particular $I\cap J=\varnothing$ by the diagonal bound.

\paragraph{Near commutation and the joint constraint.}
We show that the two paths in Figure~\ref{fig:support} end in
almost disjoint sets on these rows. The first step is to compare
the upper path with the same two factors in reverse order.
Set $M'=PQ$ and $N'=QP$. Their squared Frobenius norms are at most
$\|P\|_F^2=r-u_P\le r-0.9996$, and their inner product is
$r-L_3>r-1.00001$. Polarization gives
\[
 \|M'-N'\|_F^2<0.00082<0.03^2,\qquad
 \|M'\|_F^2>r-1.00042.
\]
In rows $I$, every entry of $P$ is at most $0.512$, so by column
balance of $Q$ every entry of $M'$ in rows $I$ is at most $0.512$.
Thus these two probability rows contribute at most $2\cdot0.512=1.024$
to $\|M'\|_F^2$. Applying Jensen's inequality
$1-\|M'_{i,\cdot}\|_2^2\ge\sum_j P_{ij}(1-\|Q_{j,\cdot}\|_2^2)$ to all
rows $i\notin I$ and summing yields
\[
 \sum_j\bigl(1-P(I,j)\bigr)\bigl(1-\|Q_{j,\cdot}\|_2^2\bigr)
 \le\sum_{i\notin I}\bigl(1-\|M'_{i,\cdot}\|_2^2\bigr)<0.02442.
\]
For $j\in I$, disjointness gives $1-P(I,j)>0.998$, so
$\max_k Q_{jk}\ge\|Q_{j,\cdot}\|_2^2>1-0.02442/0.998>0.975$.
Let $k$ attain this maximum. If $k\notin I$, then
$P_{k,p(k)}>1-0.002=0.998$, so $N'_{j,p(k)}>0.975\cdot0.998>0.973$,
contradicting $M'_{j,p(k)}\le0.512$ and $\|M'-N'\|_F<0.03$. Thus
$k\in I$ for each $j\in I$, giving $Q(I,I^c)<0.05$ and hence
$N'(I,J^c)\le Q(I,I^c)+P(I,J^c)<0.052$. Since $M'$ and $N'$ have row
sums one, comparing their four entries on $I\times J$ by Cauchy gives
$|M'(I,J^c)-N'(I,J^c)|=|M'(I,J)-N'(I,J)|\le2\|M'-N'\|_F<0.06$, so
$M'(I,J^c)<0.112$.

We can now use the fact that all three marginals come from one tensor.
By column balance,
$Q(J,J^c)-M'(I,J^c)\le\sum_{j\in J}(1-P(I,j))Q(j,J^c)\le P(I^c,J)$,
whence $Q(J,J^c)<0.114$. Splitting $A\in I,C\notin J$ in the common
tensor according as $B\in J$ gives
$R(I,J^c)\le P(I,J^c)+Q(J,J^c)<0.116$. Since $I,J$ are disjoint and
have equal size, column balance yields $R(J,J)\le R(I^c,J)=R(I,J^c)$.
Splitting the intermediate index of $R^2$ by membership in $J$ gives
\[
 R^2(I,J)\le R(I,J^c)+R(J,J)<0.232,
\]
and therefore
\[
 \sum_{i\in I}\langle M'_{i,\cdot},(R^2)_{i,\cdot}\rangle
 \le M'(I,J^c)+R^2(I,J)<0.344.
\]
Every other row contributes at most one, so $L_1>2-0.344=1.656$,
contradicting $L_1<1.041$.

\paragraph{Classification.}
Only the small-error case $x,y<10^{-5}$ remains. We can now round
the two matrices and exploit the integrality of the resulting cycle
loss. Take nearest permutations $p,b$ for $P,Q$.
The mass of $Z$ outside $(i,p(i),(pb)(i))$ is at most $x+y$
by the union bound. Since each first-coordinate mass is one, the
entrywise distance to the unit tensor there is at most
$2(x+y)<4\cdot10^{-5}$. Telescoping traces costs at most this
distance per factor, since the remaining product is doubly stochastic.
The three losses together change by less than
$12\cdot4\cdot10^{-5}=0.00048$. By Lemma~\ref{lem:coupled}
($L\ge3-6\eta$) and~\eqref{eq:A11} ($L<3+257q$), the integer loss
\[
 d(pb,1)+d(p,b)+d(pb,bp)
\]
lies strictly between $2$ and $4$ and must therefore equal three, where
$d$ is Hamming distance and $1$ is the identity. Both permutations are
derangements since a fixed point would give a diagonal entry at least
$1-10^{-5}>\eta$. Each positive distance is at least two, so precisely
one is positive. If only the last were positive, $p=b$ would contradict
it. Thus $b=p$ or $p^{-1}$ and $d(p^2,1)=3$. Exactly three points lie
outside transpositions, and they form a three-cycle.

Reversing the coordinates back replaces the two step maps by
$b^{-1},p^{-1}$, preserving these alternatives. Undoing the
balancing and multiplying by $q$ now gives, for the corresponding
candidate $z_*$ of Section~\ref{sec:A2},
\begin{equation}\label{eq:A12}
 \begin{aligned}
 \epsilon:=\sum_{\alpha\notin\operatorname{supp}z_*}z_\alpha
 &\le q(x+y+B)<3\cdot10^{-5}q,\\
 \max_{i,a}|m_i(a)-q|&\le4q^2 ,
 \end{aligned}
\end{equation}
since $B<116q$.

For the uniform marginals of Proposition~\ref{prop:balanced}, the
same argument works with zero error. In particular it no longer
needs the large-order estimates.

\begin{corollary}\label{cor:balanced_odd}
For odd $r\ge5$ and a single common label law with uniform
one-coordinate marginals, the optimizers attaining $H_4(r)-3q^4$ in
Proposition~\ref{prop:balanced} are precisely the two forms of
Theorem~\ref{thm:B} with uniform weights $1/r$ (relative three-cycle
weight $x=1$).
\end{corollary}
\begin{proof}
Expand the four independent copies of the common law as in
Proposition~\ref{prop:balanced}. Every positive-weight term in the
resulting convex combination must attain $H_4(r)-3q^4$. In that proof,
the nonconstant closed permutation path costs at least $4q^4$, and the
constant involution case has $p(K_4)\ge q^4$, costing at least $5q^4$
in the final difference. Hence every surviving term has $U\ge3q^4$;
since $r\ge5$ gives $1-3q>0$, the identity of
Proposition~\ref{prop:balanced} forces $T=0$ and $U=3q^4$ termwise.
By multilinearity in the four position tensors, the original common law
also satisfies $T=0$ and $U=3q^4$. For the scaled common tensor $Z$
this gives $\eta=0$ and $L=3$.

\emph{Excluding the split rows at equality.} After reversal take
$x\ge y$. If $0<x<1$, then $a=(1-x)(1-y)>0$ and
$\min(1,2-2x)-a>0$ (at least $x$ for $x\le1/2$ and $(1-x)(1+y)$ for
$x\ge1/2$), so~\eqref{eq:A10} gives $L>3$, a contradiction. If $x\ge1$,
each $L_i\ge x$ forces $x=L_1=L_2=L_3=1$ and $u_P=1$. Then the
nonnegative sum~\eqref{eq:uP} vanishes identically, so $P$ consists of
permutation rows outside a two-element set $I$ and two identical rows
on $I$ uniform on $J=p(I)$, with $I\cap J=\varnothing$ by $\eta=0$.
Moreover $r-1=\langle PQ,QP\rangle\le\|PQ\|_F\|QP\|_F\le r-1$ forces
$PQ=QP$ and $\|PQ\|_F^2=r-1$. Since the rows of $PQ$ on $I$ contribute
at most $1$ to $\|PQ\|_F^2$, every row of $Q$ outside $J$ is
deterministic; in particular the rows of $Q$ on $I$ are deterministic
and must map into $I$, as otherwise $QP$ would have an entry $1$ in a
row of $I$ where every entry of $PQ$ is at most $1/2$. Therefore
$(PQ)(I,J^c)=(QP)(I,J^c)=0$, whence $Q(J,J^c)=0$, $R(I,J^c)=0$,
$R(J,J)=0$, and $R^2(I,J)=0$, forcing $L_1\ge2$, a contradiction.
Thus $x=y=0$, and the integer-loss classification above gives precisely
the two forms with uniform weights $1/r$.
\end{proof}

\section{Exact optimization near the two supports}\label{sec:A7}
Stability has left two ways to perturb a candidate. We can put
mass on a new triple, or redistribute mass among the old triples.
The first change has a strictly negative first variation. For the
second, a single marginal already records every change of weight on
the support, so the quadratic loss in the marginals will suffice.

\subsection{The derivative at a new atom}
We call a fixed triple $\alpha\in[r]^3$ inserted at one position
a \emph{tag}. Summing over the four possible positions computes the
derivative with respect to the mass of that triple. The estimate below
holds for both orientations and every odd $r\ge5$.
Interpret $F$ and $\rho$ as homogeneous quartics, including an independent
draw for every isolated position in every term. At $z_*$, $\rho=F$ since
there are no failed triangles. In a neighborhood of $z_*$ every marginal
entry is below $1/3$ since $u=1/(t+3x_*)<1/3$. This bounds every
conditional failure in \eqref{eq:A1}, so \eqref{eq:A5} gives $\rho\le F$ throughout the
neighborhood. In particular the support gradients agree at $z_*$,
and the off-support derivatives of $\rho$ are at most those of $F$.
Indeed one can compare along the segment to any point mass and use
homogeneity and equality of the values at $z_*$. On the support, the
gradient of $F$ is constant, say $\lambda_*$. Symmetry gives constancy
within each block because cyclic shifts and permutations of equal
cycles preserve the tests. The total triple mass $3x/(t+3x)$
has positive derivative, so stationarity in \eqref{eq:A2} equates
the two constants.

We claim that for any off-support tag $\alpha$,
\begin{equation}\label{eq:A13}
 \partial_\alpha \rho(z_*)\le \partial_\alpha F(z_*)
                 \le\lambda_*-3v^3.
\end{equation}
\emph{Forests rooted at the tag.} For this calculation use
unnormalized weights $1,x$ with $x=x_*$, so that
every gradient numerator is multiplied by $D_x^3$ relative to probability
scale. Insert the tag at each of the four positions in turn and sum
over the other three positions. If $j$ tag coordinates belong to the
three-cycle, let $W=(w_1,w_2,w_3)$ have $j$ entries $x$ and the rest $1$.
Write $m_2=t+3x^2$. Up to a common additive constant the forest numerator is
\begin{equation}\label{eq:A14}
 \begin{aligned}
 B_j=4\bigg[&
 (m_2-D_x^2)\sum_i w_i+
 D_x\left(2\sum_i w_i^2+\sum_{i<j} w_iw_j\right)
 \\[-1pt]
 &{}-3\sum_i w_i^3-\sum_{i\ne j}w_i^2w_j-w_1w_2w_3\bigg].
 \end{aligned}
\end{equation}
To check the formula, root the component containing the tag at
the tagged position. An isolated tag contributes a constant.
In each branch the first comparison forces all the raw indices.
The branch therefore contributes the corresponding $w_i$ raised
to the branch size. An isolated untagged vertex contributes $D_x$ and an
untagged edge contributes $m_2$. Thus a single branch of size one gives
the first term including the disjoint-edge possibility. For a component
of size three the two other vertices form a branch of size two (two
choices of second vertex per first neighbor), or two singletons.
For a spanning tree the branch sizes are $3$, $2+1$, $1+1+1$, with
three trees on the remaining vertices for a specified first neighbor in
the size-three case and one per specified assignment of distinct neighbors
in the other cases. The signs are the forest inclusion-exclusion signs.

\emph{Closing a cycle through the tag.} Fix the position of the
tag on a four-cycle. The incident comparisons specify two of its
coordinates. The first forces all three indices along the remaining
path, in its own component. The second decides whether this unique
possible extension closes the cycle. In particular
different components give zero. Each of the three coordinate pairs occurs
four times, once per tag position. On a paired component all four require
the usual support relation (flip for $AB,BC$, identity for $AC$), since
every support tag closes every cycle there and the closing coordinate
is uniquely determined by the first. An off-support tag has at most one
pair satisfying the support relations, since any two determine a support tag.

Number the three-cycle by $0,1,2$ with $p(i)=i+1\bmod 3$.
The following arrays give the numbers of extensions over all tag positions
and cycles, for tag $(0,i,j)$, row $i$, column $j$.
\[
 b=p:\quad\begin{pmatrix}4&4&3\\5&4&8\\5&0&3\end{pmatrix},
 \qquad
 b=p^{-1}:\quad\begin{pmatrix}2&2&4\\8&4&5\\4&5&2\end{pmatrix}.
\]
Each entry can be recovered by following the offsets around the
cycle. For each tag position $h$ and
each ordered cycle in Section~\ref{sec:A2}, rotate it to $(h,l,m,n)$. At an untagged
vertex $a$, the label facing $d$ is its raw index plus
$\sigma(a,d)$, where the offsets in increasing neighbor order are
$(0,1,2)$ or $(0,1,0)$, respectively. Start with the tag coordinate
facing $l$. Add $\sigma(a,d_{\rm next})-\sigma(a,d_{\rm prev})$ at
$a=l,m,n$ along the cycle and count one if the result modulo three
equals the tag coordinate facing $n$. This gives the arrays and also
shows why rotation of all labels suffices. For two coordinates in the
triple block and one elsewhere only their pair contributes, with at most
three successes. Indeed of its four tests, the cycle failing on the
triple support occurs once for $AB,BC$ and twice for $AC$, as seen from
the factor multiplicities in Section~\ref{sec:A5}. Its closing relation differs
from the support relation at every input, whereas the remaining tests
require that relation.

\emph{The derivative gap.} A triple-block support tag therefore has numerator $B_3+8x^3$ up to
the same constant. For an off-support tag the cycle contribution is at
most $b_j$, where $(b_0,b_1,b_2,b_3)=(4,4,3x^3,5x^3)$.
Writing $h=1-x\in(0,1/10)$, the four lower bounds
$B_3+8x^3-B_j-b_j$ expand in increasing order of $j$ to
\[
 \begin{aligned}
 &4+h[48-60h+20h^2+s(36-36h)+12s^2],\\
 &4+h[24-32h+8h^2+s(24-20h)+8s^2],\\
 &5+h[9-13h+3h^2+s(12-8h)+4s^2],\\
 &3x^3 .
\end{aligned}
\]
All are at least $3x^3$. Division by $D_x^3$ proves \eqref{eq:A13}, with equality
in the $F$ bound attained by some tags. In particular $3v^3>2q^3$ and
$3v^3=(3-o(1))q^3$.

\emph{What the triangle terms contribute.} To check the effect of
the terms discarded from the quartic, transfer mass from the support tag
with first coordinate zero to the corresponding tag in the opposite
orientation. At first order the change per unit mass in the sum of cycle
probabilities is $-3v^3$ (five extensions instead of eight). The increases
in the sums for triangles, triangles with pendants, five-edge sets and
the six-edge set are respectively $3v^2,9v^3,v^3,0$. For example in each
orientation the new tag gives three triangle extensions over all root
positions and triangles, each with a free fourth vertex. The pendants
force that vertex in three ways per triangle, and exactly one five-edge
extension survives. These counts also follow by inserting the tag in each
position and listing the $3^3$ remaining triple-block assignments for
connected terms. For each
assignment of the other three indices form its six equality bits.
For $j=5,6$ add $\binom{\ell}{j}$ if $\ell$ bits are set.
For pendant terms count a triangle of set bits once per additional
set bit. With two ordinary paired colors available the resulting counts
by number of ordinary triple indices are
\[
\begin{array}{c|rrrrr}
 &\text{triangles}&\text{pendants}&\text{cycles}&5&6\\ \hline
 0,1 &0&0&0&0&0\\
 2 &6&0&0&0&0\\
 3 &9&9&5&1&0
\end{array}
\]
The row with two triple indices scales linearly in $t$ because the
fourth position is free. All connected counts are unchanged. Thus the triangle loss occurs at
order $\epsilon q^2$ and cannot be offset at that order by a cycle.

\subsection{Control of the remainder}\label{sec:A8}
\begin{proof}[Proof of Theorem~\ref{thm:B}]
\emph{Controlling the displacement.} Take $z,z_*$ as in
\eqref{eq:A12}, put $\xi=z-z_*$ and let $d_A,d_B,d_C$ be its
three marginal displacements. Write
\[
 \mathcal D^2=\|d_A\|_2^2+\|d_B\|_2^2+\|d_C\|_2^2,\qquad W=\|\xi\|_1.
\]
There is exactly one support tag for each first coordinate. The absolute
changes on these tags sum to at most $\|d_A\|_1+\epsilon$. Hence
\begin{equation}\label{eq:A15}
 W\le\sqrt r\,\mathcal D+2\epsilon,\qquad W^2\le2r\mathcal D^2+8\epsilon^2.
\end{equation}
For the candidate put $d=1-x_*\in(0,1/10)$. Equation~\eqref{eq:A3}
reads
\[
 1=d\big[3s^2+9s+12-(9s+15)d+5d^2\big].
\]
The bracket is at least $3s^2$, so $d\le1/(3s^2)\le q^2$
as $s=r-5$. The marginal entries are $u=1/(r-3d)$ and
$v=(1-d)u$. Since $u\le2q$, $u-q=3dqu$ and $q-v\le du$,
their distances from $q$ are at most $3q^3$.
By convexity and~\eqref{eq:A12}, on the whole segment
$z_\theta=z_*+\theta\xi$, $0\le\theta\le1$, every marginal
entry differs from $q$ by at most $4q^2$ and is at most $2q<1/3$.

\emph{The quadratic loss.} On the simplex the empty graph contributes
a constant. The six negative single-edge terms subtract the three
squared marginal norms and the three pairwise marginal inner products. Thus their exact
remainder after first order is
\begin{equation}\label{eq:A16}
 -\tfrac12\big(\mathcal D^2+\|d_A+d_B+d_C\|_2^2\big).
\end{equation}
For each other term of $F$, differentiate twice along the segment. Each
unordered pair of positions contributes twice an expectation with signed
measure $\xi$ at the two positions and independent law $z_\theta$ at
the other two. We bound each such expectation in absolute value by
\begin{equation}\label{eq:A17}
 2q\mathcal D^2+4q^2 W^2.
\end{equation}

\begin{itemize}
\item For a spanning tree or a four-cycle, fix both signed positions. Starting
  with these two, expose the remaining vertices one by one along edges to
  an exposed vertex, possible by connectedness. Each required equality
  costs at most $2q$, even after conditioning on all earlier colors.
  Integrating against the two absolute measures costs at most $4q^2W^2$.
\item For disjoint edges, if the two signed positions share an edge, it gives
  a marginal inner product of magnitude at most $\mathcal D^2$ and the other edge
  costs at most $2q$. Otherwise each free position has a prescribed
  equality, giving $4q^2W^2$.
\item For two incident edges, a signed isolated position gives zero by total
  mass. If both leaves are signed, integration gives a bilinear form in
  two marginal displacements with the central pair distribution as matrix.
  Its row and column sums are at most $2q$, so its operator norm is at most
  $2q$ by weighted Cauchy. If the center and one leaf are signed, integrate
  the remaining leaf. Its conditional equality probability is $q+e$ with
  $|e|\le4q^2$. The constant part gives $q$ times a marginal inner product.
  The error costs at most $4q^2W^2$.

\end{itemize}
The center-leaf estimate is important here. The factor $q$ multiplies
only marginal displacements, so we avoid an error of size $q\epsilon^2$.

\emph{Combining the two losses.}
Using \eqref{eq:A15}, \eqref{eq:A17} is at most $10q\mathcal D^2+32q^2\epsilon^2$. There are
$15+16+3=34$ terms and six unordered position pairs. Taylor integration
uses $2\int_0^1(1-\theta)\,d\theta=1$. By \eqref{eq:A13}, the first variation
is at most $-3v^3\epsilon$ since the signed mass is zero. Combining
\eqref{eq:A5}, \eqref{eq:A16} and \eqref{eq:A17},
\[
 \rho(z)-\rho(z_*)\le F(z)-F(z_*)\le
 -3v^3\epsilon-(1/2-2040q)\mathcal D^2+6528q^2\epsilon^2 .
\]
By $3v^3>2q^3$ and~\eqref{eq:A12} this is at most
\[
 -(2-6528\cdot3\cdot10^{-5})q^3\epsilon
 -(1/2-2040q)\mathcal D^2 .
\]
The first coefficient is $1.80416$ and the second is positive.
Since $z$ maximizes, we have
$\epsilon=\mathcal D=0$, whence $z=z_*$ by~\eqref{eq:A15}.
Both orientations have the same value, and Section~\ref{sec:A2}
proves that its degree is three.

\paragraph{Weighted palettes.}
Discard zero-weight colors from any finite optimal weighted palette.
Project to the digraph of Section~\ref{sec:C1} and take all words
passing its tests. This gives a capped maximum for any cap at least
$r$ and at least the support size. Apply the completion of
Section~\ref{sec:effective}. Both operations can only enlarge the
word set at fixed weights. Since every new word would have strictly
positive product weight, optimality forces the word sets to agree.

In fact no distinct-index arc could have been missing before
completion. Add just that arc (and its required cross transpose),
which is admissible by containment in the completion. Fix its endpoint
colors $a,b$ in the corresponding test. Choose the other two colors
successively to pass the two and then the three remaining tests.
The original conditional bound $24q$ leaves available masses at least
$1-48q$ and $1-72q$, respectively. The newly admitted word mass
would be at least $w_aw_b(1-48q)(1-72q)>0$.

Merging identical label triples therefore yields one of the two
maximizing laws just classified, and the original relation is its
inverse image. Conversely splitting colors in this way preserves
badness by projection and preserves the density. This classifies
finite weighted palettes, without asserting a classification of
extremal hypergraph sequences.
\end{proof}

\section{The four-position bound for all orders from 22}\label{sec:B2}
For Theorem~\ref{thm:C} we work directly with the six tests of an
arbitrary admissible palette. Counting failures groups the conditional
degrees by position, while the random lists bound them by layer.
We derive both estimates here and compare them in the next section.

Fix $r\ge22$ and write $H=H_4(r)$. Work with an arbitrary admissible
digraph of Section~\ref{sec:C1} in layers $A,B,C$ and maximize over
weights, discarding zeros. As in Section~\ref{sec:C3}, the four links
(the conditional probabilities of success at a given color in each
position) sum to $4\rho$. It suffices to consider $\rho\ge H$.
We now measure degrees and the excess in units of $q$.
The quantities $E,U,V,h$ in this argument are local to
Sections~\ref{sec:B2}--\ref{sec:B5} and Appendix~\ref{app:alternate}.

\subsection{Reciprocal degrees}
In the paired construction all conditional miss probabilities equal
$q$. Divide each conditional miss probability by $q$ and call the
result the normalized degree. An internal layer has two such degrees at each
vertex, outgoing and incoming. Let $x$ be their minimum, positive because
of the missing loop. Let $c,d$ be the normalized degrees from that vertex
to the two other layers. The values depend on the layer and the color.

Fix a subset of layers and give every vertex an independent exponential
clock of rate equal to its color weight. At each vertex choose the
internal direction attaining $x$ before the experiment. Select a
vertex if its clock rings first in its chosen missing neighborhood,
including the vertex itself and all its cross misses to the selected
layers. Process the selected vertices in order of ringing. Put each
at the front of the list if it chose the outgoing direction and at
the back if it chose the incoming direction. All forward arcs are present, since earlier
selected vertices were outside the chosen missing neighborhood. At most
$r$ vertices are selected. For normalized total missing degree $z$ in this
experiment the selection probability is $w_v/(qz)$. Consequently
\begin{equation}\label{eq:B1}
 \sum_{\text{selected layers}}\mathbb E(1/z)\le1,
 \qquad z=x,\ x+c,\ \text{or }x+c+d
\end{equation}
according to the number of layers used. Here and below expectations in
one layer integrate the color law. In particular $\mathbb E x\ge1$ by Jensen.

Write $J(z,\ell)=(z-\ell)^2/z$. Summing over any $\ell$ layers in \eqref{eq:B1} gives
$\sum\mathbb E J(z,\ell)\le\sum\mathbb E(z-\ell)$ by expansion.
Let $b_e$ denote an unnormalized test failure probability and put
\[
 E=\sum_e b_e/q-6,\qquad
 h=\sum_{\rm internal\ incidences}\mathbb E(a-x),\qquad E_*=E-h/2 ,
\]
where $a$ denotes the actual normalized incidence degree. Apply \eqref{eq:B1} to
the three pairs, or to the singletons and the full set. Both give
\begin{equation}\label{eq:B2}
 \begin{aligned}
 \sum_{\rm layers}\mathbb E U&\le E_*,& U&=\tfrac12[J(x+c,2)+J(x+d,2)],\\
 \sum_{\rm layers}\mathbb E V&\le E_*,& V&=\tfrac12[J(x,1)+J(x+c+d,3)].
 \end{aligned}
\end{equation}

Indeed the sum of $2x+c+d-4$ over layers has mean $2E_*$,
since every test has two incidences and replacing the internal degrees
by their minima subtracts $h$.
In particular $E\ge0$.

\paragraph{Consecutive triples.} On positions 123 the tests use layers $A,B$ and
their cross block, and on 234 they use $B,C$ and their cross block.
Each three-test success probability is at most $1-3q+3q^2$.
We give the argument in our range because the estimate will also
be needed along a sequence approaching equality. Maximize the cubic
on its own simplex, discard zero weights and suppose the maximum
reaches or exceeds the stated value. Its three link losses sum to at most $(9-9q)q$.
Each outside link loses at least $q$ on the opposite internal test
by the singleton clock bound. Thus even after choosing one link
there is another link with loss at least $q$.
Every normalized degree is at most $a_0=8-9q$ and every internal
minimum is at most $x_0=(9-9q)/2$, since it bounds two link losses
after normalization. Write $E_3=\sum b_e/q-3$ for these tests and $h_3$
for their internal increments. By \eqref{eq:B1},
\[
 \sum_{\rm layers}\mathbb E[J(x,1)+J(x+c,2)]\le 2E_3-h_3.
\]

With $u=x-1,v=x+c-2$, we have
$2u^2+(v-u)^2\le(9/2)u^2+(5/3)v^2$ since the slack is $(3u+2v)^2/6$. This is at most
$(r-2)[J(x,1)+J(x+c,2)]$ since $(9/2)x_0,(5/3)(a_0+x_0)\le r-2$
for $r\ge22$. Increasing either internal degree from $x$ to $a$ costs
at most $(a_0+x_0-2)(a-x)\le(r-2)(a-x)$ in squared deviation.
Thus the sum of all six mean squares about 1 is at most $2(r-2)E_3$.
Inclusion-exclusion through pairs bounds the cubic by
\[
 1-3q+3q^2-q(1-2q)E_3+q^2 (r-2) E_3=1-3q+3q^2.
\]

The pair expansion used here has linear
term $2q^2 E_3$ and each centered product costs at most half the two squares.
Each incidence is used just once, at the common vertex of two tests.
No conditioning on one of the three sampled colors is used in the claim.

\paragraph{Four links.} In the quartic each endpoint link therefore loses at least
$(3-3q)q$ on the other three positions, and each middle link loses at least
$q$ on the remaining adjacent test. The sum of losses at a color is at
most $qH_0$, where $H_0=24-60q+52q^2$.
At any one position let the three normalized degrees be $a,b,c$ and put
\[
 S=a+b+c,\quad p=ab+bc+ca,\quad t=abc,\qquad
 N(q)=S-qp+q^2t .
\]

The incident tests depend on three independent colors once this position
is fixed, so the link loses at least $qN(q)$. It follows that
\begin{equation}\label{eq:B3}
 a,b,c\le N(q)\le19-57q+52q^2,\qquad x\le (H_0-2)/2\le11 .
\end{equation}

The minimum bound uses its two links and the two other losses, each at least $q$.
Also $S<25$. Otherwise AM--GM gives
\[
 qN(q)=1-(1-qa)(1-qb)(1-qc)\ge 1-(1-25q/3)^3
 >q(19-57q+52q^2).
\]
For the strict inequality divide the difference by $q$. The result
$6-(454/3)q+(14221/27)q^2$ decreases on $[0,1/22]$ and
is positive at $1/22$.
For each internal incidence here, the opposite end of its test loses
at least $qx$. If the position has $m=1$ internal incidence, the two
remaining links lose at least $(4-3q)q$ together. If $m=2$ they lose
at least that much as well. Subtracting these losses
and $qN(q)$ from $qH_0$ yields the following bound, weakened
by one unit when $m=2$.
\begin{equation}\label{eq:B4}
 x\le 19+m-57q+52q^2-N(q) .
\end{equation}

\subsection{Disjoint pairs}\label{sec:B3}
Failures of disjoint tests are independent. Their contribution
can therefore be bounded using only the six means. Put
$\delta_e=b_e/q-1$. Use $a,b,d$ for the deviations of $12,23,34$
respectively, and $e,f,g$ for those of $14,13,24$. In this subsection these
are means. Set $s=a+d$, $t=-f-g$. The disjoint error satisfies
\[
 D=ad+be+fg\le s^2/4+be+t^2/4,\qquad E=s+b+e-t.
\]
By the quadratic inequality of Section~\ref{sec:C3}, assigning
constant multiples of $w$ to each layer shows
that the symmetric matrix with diagonal $a,b,d$ and off-diagonals
$f,e,g$ in order $AB,AC,BC$ has nonnegative quadratic form on the
nonnegative orthant.

Two disjoint successful tests have product probability at least $H$.
Since $\sqrt H\ge1-3q$, their deviations sum to at most 4 by AM--GM.
Indeed if their deviations are $u,v$ then
$1-q-q(u+v)/2\ge\sqrt H$.
Combining this observation with the layer tests confines the four
variables to the following polytope.
\[
 0\le s\le4,\quad b\ge0,\quad e\ge-1,\quad b+e\le4,\quad -4\le t\le2,
 \qquad s+b+2e-2t\ge0,\quad s+2e\ge0,
\]
\[
 \lambda s+2b/\lambda-2t\ge0\qquad(\lambda=1/2,1,2,4).
\]

Here $s+2e\ge0$ is the test on $A,C$, and
$s+b+2e-2t\ge0$ uses all three layers. The last line adds the quadratic tests on $(\lambda,1,0)$ and $(0,1,\lambda)$
and divides by $\lambda$. We use the following bounds. The column for $D$ is certified by \texttt{mean.py}.

\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Case & Condition & $D\le\eta E$ & Upper bound on $N(q)$ \\
\midrule
0 & $s\le2$ and $e\le1$ & $\eta=7/4$ & $19-57q+52q^2$ \\
1 & otherwise & $\eta=11/5$ & $17-54q+52q^2$ \\
\bottomrule
\end{tabular}
\end{center}

In case 1 the mean bound uses the whole polytope. The two middle links lose
at least $4q$ together, using either the two remaining internal tests
when $s>2$ or test 14 twice when $e>1$. For an endpoint position the
other links therefore lose at least $(7-3q)q$. For a middle position
they lose at least $(7-6q)q$ even without this improvement.

\emph{Why the finite check suffices.} The exact check minimizes
$4\eta(s+b+e-t)-s^2-4be-t^2$ on the respective bounded polytopes.
Choose a minimizer in the relative interior of a smallest-dimensional
face, and a basis of its active rows. The gradient must be normal to
the face. The bordered linear system for stationarity on this affine
space is nonsingular. Otherwise a null vector gives a nonzero tangent
direction with zero second derivative, since independent active rows
exclude a pure multiplier null vector. Moving to the boundary along it
preserves the value, contradicting minimality. The code enumerates all
subsets of at most four rows, solves the nonsingular systems by rational
elimination and checks every feasible candidate. This also justifies the
simplex checks below.

\subsection{Counting failed tests}\label{sec:B4}
We next separate the contribution of disjoint tests from all terms
that can be estimated at a single position. For a fixed position and
color, let $a,b,c$ again denote the three
normalized degrees and write $u=a-1,v=b-1,w=c-1$. Define
$B=uv+vw+wu$ and
\[
 \phi(u)=\begin{cases}u^2/2&-1\le u\le1,\\u-1/2&u\ge1.\end{cases}
\]

In cyclic sums the triples $(a,b,c)$ and $(u,v,w)$ rotate together. Put
\[
 \Psi_q=q\left[(1-5q/2)B-quvw
  +\tfrac{3q}{4}\sum_{\rm cyc}(b+c)\phi(u)
  +\sum_{\rm cyc}(5qa/8-1/3)_+bc\right].
\]

We claim
\begin{equation}\label{eq:B5}
 (\rho-H)/q\le -(1-5q+13q^2/2)E+qD+
                   \sum_{\rm positions}\mathbb E \Psi_q .
\end{equation}

\emph{A pointwise inequality.} On a set of $\ell$ failed tests
let $A$ count its triangles and $T$ its spanning trees, with weight 1
per star and $3/4$ per path. Then
\[
 \mathbf1_{\ell=0}\le 1-\ell+\binom{\ell}2-T-A+\tfrac58 A(\ell-3).
\]

Each path is in just one four-cycle. A cycle probability is bounded
by the mean of the four path probabilities obtained by deleting
an edge. Subtracting this allowance from the unit weight of each
path leaves $3/4$.
The product $A(\ell-3)$
counts precisely the choices of a triangle with an extra edge. The inequality holds on all 64 patterns,
including five failures where the slack before the two triangle terms
is $-1/2$ and $A=2$. For a fixed failed triangle its contribution on
the right is the sum over its three vertices of a pendant correction
minus $1/3$ of its probability. Given the color at one such vertex,
the pendant test fails independently of the triangle with probability
$qa$. Its triangle probability conditional on that color is at most
$q^2bc$ by independence of the other two incident tests. Dropping negative
contributions gives the last term of $\Psi_q$ after division by $q$.

\emph{Taking expectations.} In the pair sum the constant is $15q^2$, the linear part $5q^2 E$
and the quadratic part $q^2(D+\sum\mathbb E B)$ by conditioning at
shared vertices. For a star its expectation is
$q^3\mathbb E(1+u)(1+v)(1+w)$. For a path, condition on the endpoints
of its middle test with failure indicator $I$. Its probability is
$q^2\mathbb E I(1+u)(1+v)$, where $u,v$ are the centered normalized
degrees for the attachments at the two ends. Expanding, the constant
and linear terms for the trees total $q^3(13+13E/2)$. Indeed the total tree weight is $4+12(3/4)=13$
and the weight per edge is $3\cdot13/6$.
Each incident pair contributes its centered product with coefficient $5q^3/2$ from
one star and two paths, using $\mathbb E[I\mid\text{one endpoint}]$
for the path terms. The star remainder is exact in \eqref{eq:B5}.

\emph{The path remainder.} To separate the contributions of the two
ends of the middle edge, use $-uv\le\phi(u)+\phi(v)$. For opposite signs with
$u\ge1$ and $v=-z$, $0\le z\le1$, the slack is
$(u-1)(1-z)+(1-z)^2/2$. The other cases follow from nonnegativity
or a square. A specified attachment occurs once with each of the two
other incident tests as middle edge. This gives the displayed
$\phi$ sum. The counts are checked in \texttt{quartic.py}.

\section{Two inequalities for the conditional degrees}\label{sec:B5}
The quantities $U,V$ group degrees by layer, whereas $\Psi_q$ groups
them by position. To compare these sums we assign a convex function to
each incidence type and call its value the \emph{price} of a degree.
The layer inequality bounds the sum of prices in one layer. The
position inequality uses the same prices, with a linear adjustment
for internal incidences, to bound the contribution of one position.

Identifying incidences with their reversals leaves six types. Each
row below lists the position on which we condition and the other
endpoints in the order used for the three degrees.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Position & Other endpoints & Types \\
\midrule
1 & 2,3,4 & 0,3,4 \\
2 & 1,3,4 & 1,2,5 \\
3 & 2,4,1 & 2,1,5 \\
4 & 3,2,1 & 0,3,4 \\
\bottomrule
\end{tabular}
\end{center}

We assign a convex function $\Phi_j$ to type $j$. The rational coefficients
are given in Appendix~\ref{sec:splines} and in the array
\texttt{cases} in \texttt{boxes.py}, one table per case of
Section~\ref{sec:B3}.
The two integers in each heading divided by $10^6$ are $P,Q$. Put $C=P+Q$ and
$L=C/2$. The six rows indexed by $j=0,\ldots,5$, also divided by $10^6$,
give $\Phi_j''/2$ on consecutive intervals cut at
\[
 0,1/2,3/4,1,3/2,2,5/2,3,4,5,6,7,8,10,12,16,19 .
\]

Take $\Phi_j(1)=\Phi'_j(1)=0$ and join with continuous first derivative.
All coefficients are nonnegative. The internal functions $j=0,1,2$
have $\Phi'_j\le L$ throughout. The verification of the following two
inequalities is described in Section~\ref{sec:B6}.

\paragraph{Layer inequality.} With $(i,j,l,m)=(0,1,4,5)$ for $A,C$ and
$(2,2,3,3)$ for $B$, for $0<x\le11$ and $0\le c,d\le19$ we have
\begin{equation}\label{eq:B6}
 \Phi_i(x)+\Phi_j(x)+\Phi_l(c)+\Phi_m(d)\le P U+Q V.
\end{equation}

Here $c,d$ correspond to the indicated cross types, so for layer $A$
they go to $C,B$ respectively.

\paragraph{Position inequality.} For an internal degree $a$ of type $i$ use
$\Phi_i(x)+L(a-x)$ where $x$ is the corresponding internal minimum.
For a cross degree $a$ use $\Phi_i(a)$. For any position with
$S<25$ obeying \eqref{eq:B3}, \eqref{eq:B4} and the case
bound on $N(q)$, with $0<x\le a$ at each internal incidence,
\begin{equation}\label{eq:B7}
 \Psi_q\le \text{sum of the three indicated quantities}.
\end{equation}

\emph{Summing over incidences.} Adding \eqref{eq:B7} over the four
positions and applying \eqref{eq:B6} and \eqref{eq:B2} gives
$\sum\mathbb E \Psi_q\le C E_*+Lh=C E$. These sums count each incidence
once. Here $E_*\ge0$ by \eqref{eq:B2}. In cases 0 and 1 respectively
$C=706/1000,686/1000$ and
\[
 C<1-(5+\eta)q+13q^2/2 \qquad(0<q\le1/22).
\]

The margins at $r=22$ are $37/60500$ and $19/121000$,
respectively, and increase with $r$.
Equation \eqref{eq:B5} now gives $\rho\le H$. It remains to prove the two local inequalities.
Equality for even $r$ follows from the paired law.

\subsection{Verification on the full domain}\label{sec:B6}
The verification uses two observations. Away from equality, affine
bounds reduce each comparison on a box to checks at its corners. Near
equality, the error in an affine bound would obscure the sign, so we
compare quadratic forms directly.

All argument boxes are closed and split along a longest side.
The integer unit of length used in \texttt{boxes.py} represents $2^{-23}$.
If a test fails, the verifier subdivides the box or stops with an error.
The only symmetry omission is $c>d$ in layer $B$, whose
two cross types coincide. The initial boxes are $[0,11]\times[0,19]^2$
for the layers and $[0,19]^3$ for the positions. Both halves include
the split point. A box entirely inside the central cube uses the
quadratic check below. The following rules
give rigorous bounds even when a box crosses spline knots.

\paragraph{Lower supports for layers.} For \eqref{eq:B6}, $J(z,\ell)$ has affine lower support at $m>0$ with slope
  $1-\ell^2/m^2$ and intercept $2\ell(\ell/m-1)$. The difference is
  $\ell^2(z-m)^2/(zm^2)$. For each interval $[a,b]$ in integer
  units the code samples at $\lceil(a+2b)/3\rceil$ and adds these
  coordinates for the appropriate arguments. It rounds the scaled
  slope and intercept down,
  safe for nonnegative arguments. The support minus the left side is
  concave and separable. Its minimum is attained at a corner. This
  also works on boxes meeting $x=0$ for all $x>0$.

\paragraph{Upper bounds at a position.} For \eqref{eq:B7}, let $R=22$, $q_0=1/R$. Freeze the positive-part coefficients
  inside the brackets of $\Psi_q$ at $q_0$, writing their sum with factors
  $bc$ as $Z$. This bounds $\Psi_q$ by a quadratic in $q$ with zero constant
  and linear coefficient $B+Z$. On $[0,q_0]$ its maximum is bounded by
  the maximum of zero, its value at $q_0$ and $q_0(B+Z)/2$. Indeed an
  interior positive maximum is half the linear coefficient times its
  location. The nonzero candidates are separately convex in $a,b,c$
  because $\phi$ and the positive parts are convex and their other
  coefficients are nonnegative. The zero bound is covered by
  nonnegativity of the three quantities in \eqref{eq:B7}.

\paragraph{Feasibility.} A box with $S\ge25$ can be discarded by \eqref{eq:B3}. When $p-2t/R\ge60$
  throughout the box, both the case bound minus $N(q)$ and the right
  side of \eqref{eq:B4} increase with $q$. The derivatives are $p-2qt-57+104q$
or $p-2qt-54+104q$, both positive.
  The test needs only the lower corner since the derivative of
  $p-2t/R$ with respect to $a$ is $b(1-c/R)+c(1-b/R)\ge0$
  on $[0,19]^3$, and similarly for the other coordinates. At $q_0$,
  the derivative of $N$ is $(1-b/R)(1-c/R)$ in the same coordinate.
  Thus the case bound can exclude the entire box
  at its lower corner. On remaining boxes satisfying this derivative
  test we may use \eqref{eq:B4} at $q_0$, denoting that multi-affine upper bound
  on $x$ by $D_0$. Otherwise use just $x\le a$.

\paragraph{Tangent comparison.} A tangent $f+g(z-z_0)$ to the price function bounds it below.
  For internal tests, adding $L(a-x)$ gives
  $f-gz_0+La-(L-g)x$. We may substitute either $a$ or, when available,
  $D_0$ for $x$ since $L-g\ge0$. The midpoint chooses the tangent and
  the substitution, both valid throughout the box. The resulting lower
  bound is multi-affine. Comparing at the eight corners with the two
  separately convex candidates proves the box, by linear interpolation
  in one coordinate at a time. The integer scale for
  \texttt{score} is $24R^2(2^{23})^3$, with the half term rounded up.
  \texttt{quartic.py} also checks the scaled formula against rational evaluation.

\paragraph{The central cube.} In the cube of radius $\epsilon=1/1024$ about $(1,1,1)$ all prices
  are quadratic on each orthant. In \eqref{eq:B6} replace each denominator in $J$
  by $\ell(1+\epsilon)$ to give a lower bound. In \eqref{eq:B7} use $\Phi_i(a)$ for
  internal terms by the derivative bound. Here $Z=0$ and
  $|uvw|\le(\epsilon/3)(u^2+v^2+w^2)$ by summing the three pair bounds.
  The $\phi$ sum is at most $(1+\epsilon)(u^2+v^2+w^2)$.
  When $B\ge0$, both $q(1-5q/2)$ and $q^2$ increase up to $q_0$.
  For mixed signs, drop negative cross products in $B$ and apply the
  same estimate separately to the positive and negative groups, setting
  the unused entries to zero. The homogeneous quadratics checked by
  \texttt{local} at $q_0$ cover both groups. Positivity is checked on all
  faces of the nonnegative unit-sum simplex by the argument of Section~\ref{sec:B3}.

On the simplex the multiplier returned by the stationary system
for a quadratic $f$ is $2f$ by homogeneity. The check gives strict
positivity for each of the $2\cdot4\cdot8=64$ forms. At the center
itself both inequalities are equalities.

We found the coefficients numerically. The verification uses only
integer and rational operations. The general polynomial checks substitute $q=1/r$,
clear denominators and check nonnegative forward differences at the
starting integer, which suffices by the Newton expansion.
In detail, for a polynomial $f$ of degree at most $d$ and an integer
$a\ge0$, $f(R+a)=\sum_{j=0}^d\binom aj\Delta^j f(R)$,
where $\Delta f(x)=f(x+1)-f(x)$. This proves the required sign for
every integer order from the indicated starting value.

The numbers of boxes visited, including internal nodes after the
symmetry test, are
\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
Case & Layer $A$ or $C$ & Layer $B$ & Endpoint & Middle\\
\midrule
0 & 23,707 & 12,548 & 6,579 & 7,553\\
1 & 29,359 & 17,427 & 4,441 & 5,697\\
\bottomrule
\end{tabular}
\end{center}
This accounts for $107{,}311$ boxes and proves the unrestricted
bound of Theorem~\ref{thm:C}.

\subsection{Strictness at every odd order from 23}\label{sec:strict}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:C}]
Fix an odd $r\ge23$ and suppose $\four=H$. We cannot assume the
supremum is attained. We will show that the strict margins in the
local estimates force the excess to vanish in the limit. This will
allow us to return to the four-position obstruction.

Take capped maxima with positive support and
caps tending to infinity, writing $\rho_j\to H$. Here $q$ is fixed,
$E_j$ is the normalized excess of Section~\ref{sec:B2}, and
$\Delta_j=4(H-\rho_j)/q\to0$. Pass to a subsequence in a single
mean regime of Section~\ref{sec:B3}.

\paragraph{The local inequalities in the limit.}
At every support color the normalized link losses sum to $H_0+\Delta_j$.
The consecutive-triple estimate applies independently of $\rho_j$.
Thus the degree bound and the bound on $N(q)$ in \eqref{eq:B3},
the right side of \eqref{eq:B4}, and the case bound on $N(q)$
increase by at most $\Delta_j$. The internal-minimum bound in
\eqref{eq:B3} increases by at most $\Delta_j/2$.
In case 1 the improvement still uses $s>2$ or $e>1$ at that index.
For disjoint tests use their product bound $\rho_j$ in place of $H$.
Since
\[
 H-(1-3q)^2=q^2(6-13q)>0,
\]
eventually $\sqrt{\rho_j}>1-3q$. Thus the disjoint constraints hold
exactly. The quadratic tests are unchanged, and the case 1 certificate
covers the whole larger polytope. Hence $D_j\le\eta E_j$ eventually.

At fixed $q>0$ the degree and minimum bounds have strict slack below
$19$ and $11$, respectively. The normalized AM--GM slack at $S=25$,
\[
 6-\frac{454}{3}q+\frac{14221}{27}q^2,
\]
is at least its value $5941/14283$ at $r=23$. Thus even the limiting
vectors satisfy $S<25$. The layer inequality \eqref{eq:B6} applies
unchanged to every color for all large $j$.

For $\delta>0$ discard temporarily colors at which any of the three
internal minima is below $\delta$. Their total weight is at most
$3\delta$ by \eqref{eq:B1}. On the remaining colors \eqref{eq:B7}
holds up to uniform $o(1)$ for fixed $\delta$. Otherwise a sequence
of violations by a fixed positive amount would have a convergent
subsequence of bounded degree vectors, giving a violation at a
feasible limit with minima at least $\delta$. Both sides of
\eqref{eq:B7} extend continuously to zero internal minima on the
bounded domain. Thus restoring discarded colors costs $O(\delta)$
in this comparison. The reciprocal terms occur only on the right
of \eqref{eq:B6}, which we continue to use on \emph{all} colors.

Sum over positions, take a limsup and let $\delta\downarrow0$.
By \eqref{eq:B2} the sum of the expected position bounds is at
most $CE_j$, so \eqref{eq:B5} gives
\[
 \frac{\rho_j-H}{q}
 \le-\left[1-(5+\eta)q+\frac{13}{2}q^2-C\right]E_j+o(1).
\]
The bracket increases with $r$. At $r=23$ its values in cases 0
and 1 respectively are
\[
 \frac{847}{66125},\qquad \frac{3503}{264500}.
\]
Both are positive. Since $E_j\ge0$, we conclude $E_j\to0$.

\paragraph{Approximation at fixed order.}
Here the number of labels is fixed. It suffices to assign labels
correctly outside a set of vanishing mass, so the two transversals
used for exact completion are unnecessary.
Set $A=qE_j$ in probability units and put
$\ell=2A/q^2$, $u=\sqrt{2A/q^3}$. Both tend to zero.
By Section~\ref{sec:C3} and $h=3$ in its notation,
$|b_e-q|\le2A$ and all conditional miss probabilities are at most
$24q$. The outgoing lists of Section~\ref{sec:C5} have shortfall
probability at most $\ell$ and intensity error at most $u$.
For a pair of independent lists, the expected excess of misses
above $r$, counted only on joint fullness, is at most
\[
 2A/q^2+48u+u^2+2r\ell .
\]
Indeed expansion about $w/q$ gives main term $b_{ij}/q^2$ for the
two layers, linear errors at most $24u$ each, and product error
at most $u^2$. Subtract at least $r(1-2\ell)$ for joint fullness.
Since the excess is then a nonnegative integer, all lists are full
and consistently matched with probability tending to one.

For a random vertex and foreign list, expansion in one intensity
and subtraction of the fullness probability similarly give expected
excess above one on full lists at most $2A/q+24qu+\ell$. Condition
on the matching event, at cost at most two eventually, and sum
over six ordered pairs. There are lists with total exceptional mass
at most $12(2A/q+24qu+\ell)=o(1)$.
Write $e_i$ for the exceptional mass and $g_i$ for the good masses
by index in layer $i$. Equal good indices cannot be adjacent, so
\[
 \|g_i-q\ind\|_2^2\le2A+2qe_i=o(1).
\]
By subtracting the equal-index mass, the missing mass on distinct
good indices in any ordered block of layers $i,i'$ is at most
\[
 2A+q(e_i+e_{i'})
 +\sqrt{(2A+2qe_i)(2A+2qe_{i'})}=o(1).
\]
Assign arbitrary labels to exceptions. Each test now changes only
on the preceding missing pairs or at exceptional endpoints, of
total probability $o(1)$. A union bound over the six tests gives
label laws of success tending to $H$. Their marginals tend to
uniform. Compactness of the fixed simplex on $[r]^3$ and continuity
give a uniform-marginal law attaining $H$, contrary to
Proposition~\ref{prop:balanced}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:even}]
Delete zero-weight colors from a finite optimal weighted palette
avoiding $S_{r+1}^{(k,k-2)}$, project to the digraph of
Section~\ref{sec:C1}, and include all words passing its tests. This
preserves admissibility and cannot decrease density, so optimality
forces equality; the resulting digraph is a capped maximum for every
cap at least its support size and $r$.

\emph{Vanishing excess.} For $k=4$ and even $r\ge22$, equality in
the upper bound of
Section~\ref{sec:B5} forces the normalized excess $E_{\mathrm{norm}}$
to vanish, because the coefficient margins $37/60500$ and $19/121000$
at $r=22$ are strictly positive and increase with $r$. Hence the
unnormalized excess $E_{\mathrm{raw}}=qE_{\mathrm{norm}}$ of
Section~\ref{sec:C3} is also zero. For general $k\ge4$ and even
$r\ge2K$, \eqref{eq:positive} directly gives $E_{\mathrm{raw}}=T=U=0$.

In Section~\ref{sec:C3}, $E_{\mathrm{raw}}=0$ implies $a_i=0$ and
$b_{ij}=q$ for every block. By the clock inequality
$\mathbb E[(d_i-q)^2/d_i]\le a_i=0$ and $d_i>0$ on the positive
support, we have $d_i=q$ everywhere, so the representative-list
intensity in Section~\ref{sec:C5} is exactly $w/q$ and every list is
full almost surely. Between two independent full lists, the number of
missing pairs is at least $r$ by Hall's theorem and has expectation
$b_{ij}/q^2=r$, so all pairwise matchings are exact and consistent
almost surely. For any vertex and foreign list, the number of misses is
at least $1$ and has expectation $b_{ij}/q=1$, hence equals $1$ almost
surely. By finiteness of the support, there exists a choice of lists
for which every positive-weight vertex is good simultaneously.

\emph{Recovering the palette.} In each layer the $r$ good class masses $g_{ia}$ satisfy
$\sum_a g_{ia}=1$ and $\sum_a g_{ia}^2\le b_{ii}=q$, so Cauchy forces
$g_{ia}=q$ for every $i,a$. Because $h=k-1\ge3$, within-index pairs
have no arc in any internal or cross block, already accounting for the
full miss mass $\sum_a g_{ia}g_{ja}=q=b_{ij}$ in every ordered block.
Positivity of weights rules out any missing arc between distinct
indices. Merging colors with the same label vector yields a label law
with uniform one-coordinate marginals. For $k=4$, the identity in the
proof of Proposition~\ref{prop:balanced} holds for even $r$ as well, so
equality with $H_4(r)$ and $1-3q>0$ force $T=U=0$; for general $k\ge4$
and $r\ge2K$, we already have $T=U=0$. Lemma~\ref{lem:paired} therefore
forces the paired law up to relabeling. No word could have been added
at the projection step because every word has positive product weight,
so the original palette is a blow-up of the paired palette. If all $N$
colors have equal weight $1/N$, each of the $r$ paired-law classes has
mass $1/r$ and hence contains $N/r$ colors, so $r\mid N$.
\end{proof}

\section{Comparison and open questions}\label{sec:open}
Irrationality alone distinguishes the odd-order values of
Theorem~\ref{thm:B} from the rational values in the list mentioned
in the introduction.
For even orders we solve for the index in each of the two listed
expressions that can approach one. In either case the index would
have to lie strictly between consecutive integers.

At $k=4$, the list of Lin, Sun, Wang and Zhou~\cite[Theorem~1.7]{LSWZ}
consists of $1-1/j$, $(1-1/j)^2$, $(j-1)/(2j)$ for $j\ge2$,
and the constants $81/256,1/16,1/48$. Their theorem asserts inclusion.
The even values in Theorem~\ref{thm:C} are outside this list.
Indeed, for $r\ge22$, $H=H_4(r)>1/2$ and
\[
 \frac{r+5/2}{6}<\frac1{1-H}<\frac{r+3}{6},
 \qquad
 \frac{r+1}{3}<\frac1{1-\sqrt H}<\frac{r+2}{3}.
\]
Neither open interval contains an integer. For an explicit check set
\[
 D_{a,c,l}(r)=(r^3-6r^2+15r-13)(r+c)^a-r^3(r+c-l)^a .
\]
Comparing $H$ to $(1-l/(r+c))^a$ suffices since all bases are
positive. The initial forward differences at $22$, starting at
order zero, are
\[
\begin{array}{c|rrrr}
 &0&1&2&3\\ \hline
 2D_{1,5/2,6}&1013&49&0&0\\
 -D_{1,3,6}&787&103&6&0\\
 D_{2,1,3}&5069&484&22&0\\
 -D_{2,2,3}&52632&8071&782&36
\end{array}
\]
All four polynomials have degree at most three, as does
$r^3(2H-1)=r^3-12r^2+30r-26$, whose forward differences at
$22$ are positive. The values in Theorem~\ref{thm:B} are outside
the list by irrationality. This comparison concerns only that list.

\paragraph{Open questions.}
The first question concerns the gap between our two cutoffs.
How far can the sufficient odd threshold $10^8$ in
Theorem~\ref{thm:B} be lowered? In particular, what is the unrestricted
value at $r=23$, where Theorem~\ref{thm:C} gives strictness?
Determine the unrestricted four-uniform densities for
$r\in\{3,\ldots,20\}$. The odd order $21$ also lies outside
Theorem~\ref{thm:C}.

For $k=5$ and $r=4,6$, can one remove the hypotheses on the marginals
and the label representation? For fixed $k\ge5$ and large odd $r$,
does the maximum of $G_{k,r-3}$ give the exact density? Is this
density irrational of degree exactly $k-1$ over $\mathbb Q$?
Differentiation cancels the leading term in the
stationary equation, giving an upper bound $k-1$ for the degree
of the candidate at an isolated interior optimum. Irreducibility
and the degree of the value require further arguments.

\appendix
\section{An elementary bound and a limitation of the local inequalities}\label{app:alternate}
How much of the four-position bound can we recover by matching
lists alone? Padding short lists with dummy vertices lets us compare
degrees across layers and gives an elementary proof for a smaller
range of orders. At the other end of the range, a single choice of
degrees shows a limitation of the two local inequalities.

\subsection{A second proof for orders from 54}\label{sec:B7}
We prove the upper bound in Theorem~\ref{thm:C} for $r\ge54$.
As in Section~\ref{sec:B2}, maximize over weights and assume $\rho\ge H$.
We dispense with the piecewise quadratic tables by estimating the
variance directly from the matched lists. Use unnormalized degrees $d$
and write $E'=qE$ for the unnormalized excess.
Equations~\eqref{eq:B1}--\eqref{eq:B3}
justify the consecutive triple estimate and give
$M=4(1-H)-5q+3q^2\le19q$ for all degrees and
$m=2(1-H)-q\le11q$ for internal minima. For $r\ge54$,
$M<1/3$. Conditional independence of the three incident tests at
one position gives the upper bound on their degree sum
$T=3[1-(1-M)^{1/3}]\le22q$. For this use the loss bound on the
whole link and AM--GM on the conditional success factors, followed by
$1-(1-22q/3)^3\ge19q$ for $r\ge54$.
Also $A_0=\sum_i(\mathbb E x_i-q)\le2E'$ for the three unnormalized
minima $x_i$. This follows from the full three-layer quadratic test in
Section~\ref{sec:B3} and domination by the internal means.

\emph{Matching lists of different lengths.} Draw independent
singleton-layer lists as in \eqref{eq:B1}, padding them to length
$r$. Match each pair of lists separately along missing pairs,
treating a dummy as missing everything. If Hall's condition failed, a
set and the complement of its neighborhood would together contain
more than $r$ vertices. All would be real, with every cross arc present,
so concatenating the two sublists would give a forbidden list. Give real slots masses $X=x_i$ and dummies mass zero.
The inclusion probability $w_v/x_i(v)$ implies that in one layer
\[
 \mathbb E\sum X=1,\quad
 \mathbb E\sum X^2=\mathbb E x_i,\quad
 \mathbb E\sum (X-q)^2=\mathbb E x_i-q.
\]

Use each minimum for both internal baseline degrees, and the conditional
expected matched partner mass given selection for each cross baseline.
This $d_0$ is at most $d$ since the other list is independent and the
expected total mass of selected missing neighbors equals their original
mass. Each endpoint mean of a matched cross block is $\mathbb E\sum XY$.
Writing $u=X-q,v=Y-q$ and summing over the three matchings, including
expectation over the lists, gives
\[
 E_0=\tfrac12\sum\mathbb E(u+v)^2
     =A_0+\sum_{i<j}(\mathbb E\sum XY-q),\qquad
 \sum_d\mathbb E(d-d_0)=2(E'-E_0).
\]

\emph{Variance about the paired value.} The variance
$V_0=\sum_d\mathbb E(d_0-q)^2$ is at most
$\sum\mathbb E (X+Y)(u^2+v^2)$ by conditional Jensen. Indeed a match
accounts for $Xu^2+Yv^2$ internally and $Xv^2+Yu^2$ across layers.
We have
\[
 (X+Y)(u^2+v^2)\le3q(u^2+v^2)+m(u+v)^2.
\]

Scale $X,Y,m,u,v$ by $1/q$ for this check and put $s=u+v$.
For $s\le1$ it is immediate. For $1<s\le m-1$ use
$u^2+v^2\le s^2+2s+2$ and
$(s-1)(s^2+2s+2)=(s+1)s^2-2$. For $s>1$ and $s>m-1$ both
deviations are positive and $u^2+v^2\le(m-1)s$.
Returning to probability units,
\[
 V_0\le6qA_0+2mE_0\le12qE'+22qE_0,\quad
 V'=\sum_d\mathbb E(d-q)^2\le V_0+56q(E'-E_0)\le68qE'.
\]

The increment uses $d+d_0-2q\le28q$.

\emph{Incident and disjoint pairs.} For the centered incident pair
sum $W'$ at one position discard
opposite-sign products. Negative magnitudes can only decrease when
degrees increase. Their pair sum is at most the sum of baseline negative
squares. For positive parts of final sum $S'$ and total degree increment
$h'$, the pair sum is at most
\[
 (S')^2/3\le(9/8)(S'-h')_+^2/3+S'h'/2.
\]

For $h'\le S'$ the slack is $(S'-3h')^2/24$, and for $h'\ge S'$
the linear term suffices. Use Cauchy on the baseline positive parts
and $S'\le T$. Summing and integrating gives
$W'\le(9/8)V_0+T(E'-E_0)\le(153/4)qE'$.
For disjoint means the sum of negative magnitudes in normalized units
is at most $a+b+d$ from Section~\ref{sec:B3}, by applying the quadratic test to each
pair. This is at most $2E$. Positive deviations total at most $3E$.
Two positives in a disjoint pair have sum at most 4, so their product
is at most their sum. Two negatives have magnitudes at most 1, so the
product is at most half their sum of magnitudes. Thus $q^2D\le4qE'$.

\emph{Tree terms.} The tree calculation in Section~\ref{sec:B4} works with the weaker pattern coefficient
1 in place of $5/8$, since $3M\le1$. For a centered star remainder,
a negative product has a negative factor of magnitude at most $q$. The other two cost half the sum of their squares, giving $qV'/2$ in
total. In normalized units the unweighted path cost at a position is
bounded by $\sum_{\rm cyc}(b+c)\phi(u)$. Replace $u,v,w$ by their
absolute values inside degrees and use that $\phi(u)=\phi(|u|)$ on
the allowed domain. Rearrangement bounds this by
$\sum 2(1+|u|)\phi(|u|)\le(9/4)\sum u^2$.
For $z\in[0,1]$ the ratio is at most 2, and for $z\ge1$ the
slack is $(z-2)^2/4$. This gives the weaker bound $3qV'$
before the $3/4$ weighting. In particular
\[
 \rho-H\le -(1-5q+13q^2/2)E'+(1-5q/2)W'+q^2D+11qV'/4.
\]

Substitution gives a strictly negative coefficient on $E'$ for
$r\ge54$. At $r=54$ the coefficient is $-2237/23328$.
Indeed after division by $E'$ when it is positive, the upper bound
is
\[
 -1+5q-13q^2/2+(1-5q/2)(153/4)q+4q+(11/4)68q^2,
\]
which increases with $q>0$. If $E'=0$ the displayed bound on
$\rho-H$ already suffices.

\subsection{An obstruction at order 20}\label{sec:obstruction}
For $r=20$ the separate inequalities \eqref{eq:B6} and \eqref{eq:B7}
cannot hold with the full case~0 budget
$C=1-(5+7/4)q+13q^2/2$, even allowing arbitrary nonnegative
prices vanishing at one and any $P,Q\ge0$ with sum $C$.
At position 1 take $a=b=c=8$ and internal minimum $x=1$.
These satisfy the local restrictions including the sum bound, since
\[
 S=24,\qquad N(q)=392/25<407/25,\qquad
 20-57q+52q^2-N(q)=8/5.
\]
For each of the cross types $j=3,4$, apply \eqref{eq:B6} in
its layer with $x=1$, that cross degree $a$ and the other one $1$.
Then $U=(a-1)^2/[2(a+1)]$ and $V=(a-1)^2/[2(a+2)]\le U$.
Thus $\Phi_j(a)\le CU$. Equation~\eqref{eq:B7} would require
\[
 \frac{4927}{800}=\Psi_q
 \le C\left(\frac72+\frac{49}{9}\right)=\frac{29141}{4800}.
\]
The left side exceeds the right by $421/4800$. This excludes the
local inequalities with this budget. It leaves open whether any
maximizing palette can realize the proposed degrees.

\section{Restricted optima in uniformities four and five}\label{app:small}
For small orders we can sometimes identify the optimum by imposing
structure on the palette. On four positions we either prescribe a
common partition or bound the number of colors. On five positions
we first fix the marginals, then ask how far the paired law remains
optimal as the weights vary. Each conclusion below is confined to
its stated class.

\subsection{Four positions with a shared partition}\label{sec:shared}
\begin{proposition}
For $r=3,4$ suppose there is a common partition of the
positive support into $r$ nonempty classes. Suppose in each internal
layer there are no arcs within a class and every transversal admits a
transitive ordering. Then the optimal densities are respectively
$54/343$ and $15/64$. The cross relations can be arbitrary subject to
badness. The number of colors within each class is unrestricted.
\end{proposition}
\begin{proof}
\emph{Replacing classes by representatives.} Let $w_i$ now denote
class masses. Independently draw two lists $L,R$
of representatives, one per class, using the conditional color laws.
Choose four independent class indices $a,b,c,d$. Use representatives
$L_a,L_b,R_c,R_d$. Whenever $a=b$ or $c=d$, both the original and
this experiment fail. Otherwise these four representatives have exactly
the original conditional law because the lists are independent and
each list uses distinct indices. Also $b=c$ forces failure.

For each of 13, 24, 14 the corresponding two layers on $L,R$ have
transitive orderings. Hall gives a perfect matching of missing pairs
by the list argument of Section~\ref{sec:B7}. Once the lists are fixed, we obtain an upper bound on the success
probability by requiring only
\[
 a\ne b,\quad b\ne c,\quad c\ne d,\quad
 c\ne P(a),\quad d\ne Q(b),\quad d\ne R'(a)
\]
for three permutations. We may choose the permutations independently
in this relaxation. In particular no consistency of the three
matchings is assumed.

\emph{Reducing the quartic forms by symmetry.} For independent
class indices of common law $w$, the module \texttt{small.py} enumerates
all $216$ or $13{,}824$ triples,
respectively. Under simultaneous relabeling of variables there are
22 or 364 orbits of quartic forms, respectively, from
74 or $6{,}503$ distinct labeled forms. To obtain them, sort the
indices of each accepted word and collect the resulting multiset.
On encountering a new multiset, mark every permutation of its
variables as seen. For target $u/v$ homogenize the gap as
$u(\sum w_i)^4-v\rho$. Represent it as a symmetric four-linear form
evaluated on four copies of the weight vector. For a sorted monomial
with word multiplicity $m$ among all words and count $n$ among successes,
its symmetric tensor entry, scaled by 24, is $24u-24vn/m$.

\emph{Certifying the bound on the simplex.} By multilinearity,
nonnegative entries on all quadruples of simplex vertices certify
the whole simplex. Otherwise bisect its longest edge and
check the two child simplices. The code doubles the retained vertices
and uses the sum for the midpoint, so all updates are integral. More explicitly, if vertex
$i$ is replaced by the sum of $i,j$ and occurs $l$ times in a
quadruple, use the sum over $a=0,\ldots,l$ of the old entries
with $a$ occurrences of $i$ replaced by $j$, multiplied by
$2^{4-l}\binom la$. The common positive scaling has no effect on signs. One
orbit for each $r$ first uses a subdivision from an interior point by
coning to the facets. The point is a permutation of $(3,3,1)/7$ for
$r=3$ or uniform for $r=4$. Maximum subdivision depths, counting the
initial cone when used, are 5 and 7. This proves the upper bounds.

\emph{Attainment.} For $r=4$ the paired construction attains the target. For $r=3$ use
the same labels $(i,P(i),i)$ in $A,B,C$ with $P$ exchanging the first
two colors and fixing the third. At masses $(3,3,1)/7$ the ten words
have numerator $378$ over $7^4$, giving $54/343$. Both constructions
have complete bidirected internal relations between distinct colors.
\end{proof}

\subsection{Four leaves on at most three colors}
At $r=3$ the maximum over all bad weighted palettes on at most
three colors is $54/343$. This assertion and the preceding
proposition leave the unrestricted four-leaf problem open.

\emph{Enumerating the word sets.} Add zero masses to reach three
colors if necessary.
Any word with equal adjacent letters creates a loop, so only
$3\cdot2^3=24$ words are possible. Order them lexicographically
and recursively extend a set by each word after its last word.
At every node take the union of the arc blocks and discard the branch
if there is a transitive four-list. This test is monotone under adding
words. To test a candidate set of vertices for a list of length $l$,
try each vertex as first and recurse on its out-neighbors in that
set with length $l-1$. A nonempty set suffices at length one.
Lemma~\ref{lem:blocks} proves that this counts exactly the bad palettes.

No letter occurs more than twice. For each index $i$, with other
indices $j,l$, record the coefficients of $w_j^2w_l^2$ and
$w_i^2w_jw_l$ as a pair. Coefficientwise domination preserves an
upper bound on the nonnegative orthant. Sorting the three pairs
identifies relabelings. The enumeration in \texttt{census.py} gives
$37{,}738$ bad palettes, $1{,}322$ polynomials and $47$ maximal
coefficient vectors, forming $11$ orbits.

\emph{Maximizing the remaining forms.} The orbit with pairs
$(0,4),(0,4),(2,0)$ is the ten-word
construction above. If the first two masses have sum $s$ and
product $p$, then
\[
 \rho=2p^2+4ps(1-s)\le s^3-\tfrac78s^4,\qquad
 8\cdot343\left(\frac{54}{343}-s^3+\tfrac78s^4\right)
 =(7s-6)^2(49s^2+28s+12).
\]
Here $p\le s^2/4$ and equality in the density bound occurs at
$(3,3,1)/7$. For each remaining orbit substitute the barycentric
coordinates of a triangle into $54(\sum w_i)^4-343\rho(w)$.
Positive coefficients imply positivity throughout the closed
triangle, since at least one coordinate is positive. If this test
fails, join the three edge midpoints and repeat on the four resulting
triangles. Starting from the unit simplex, at most two subdivisions
suffice. Doubling each new vertex at a step clears all midpoint
denominators by homogeneity. This proves the three-color assertion.

\subsection{Five positions with uniform marginals}\label{sec:five}
Return to the notation $T,U$ of Section~\ref{sec:C4}. Total variation
between probability vectors is half their entrywise $\ell^1$ distance.
Here the four labels may be arbitrarily dependent. We fix only
their individual distributions, each of which is uniform.

For all $r\ge4$ even, $H_5(r)$ is the maximum among all label laws
with these marginals. In fact the upper bound applies to any ten tests
of independent inputs having all conditional miss degrees identically
$q\le1/4$.

The certificate starts with forest counts, whose expectations we
know by leaf deletion. We then add terms of expectation zero so that
the desired comparison holds on every possible graph of misses.
Let $N_J$ count the labeled
edge subsets of the observed miss graph on five positions isomorphic to
$J$, with $m_J$ their count in $K_5$. Omit isolated vertices, and write $P_j$ for a path on $j$ vertices. Put
$u=q/(1-2q)$, so $0\le u\le1/2$. Form the sum of $w_F N_F$ over
forest types, with weights as follows.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Forest & $m_F$ & $w_F$ \\
\midrule
empty & 1 & 1 \\
edge & 10 & $-1$ \\
two incident edges & 30 & 1 \\
two disjoint edges & 15 & 1 \\
three-edge star & 20 & $-1$ \\
$P_4$ & 60 & $-3/4-u/4$ \\
$P_3$ and a disjoint edge & 30 & $-1$ \\
four-edge star & 5 & 1 \\
tree of degrees $3,2,1,1,1$ & 60 & $3/4+u/6$ \\
$P_5$ & 60 & $2/3+u/3$ \\
\bottomrule
\end{tabular}
\end{center}

For each row below add
$c[(1+2u)N_J-u(m_J/m_I)N_I]$. A paw is a triangle with a pendant edge.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
$I$ & $J$ & $c$ \\
\midrule
triangle & paw & $(1-u)/3$ \\
triangle & triangle and disjoint edge & $1/2-u/6$ \\
paw & triangle with two leaves at the same vertex & $-u/3$ \\
paw & triangle with leaves at different vertices & $-1/6$ \\
paw & triangle with a path of length two attached & $-1/4$ \\
four-cycle & four-cycle with a pendant edge & $-1/4$ \\
$K_4$ & $K_4$ with a pendant edge & $5/12+u/6$ \\
\bottomrule
\end{tabular}
\end{center}

The result dominates
\[
 1_{\{\mathrm{empty}\}}+(N_\triangle+N_{P_4}-4N_{C_4})/24.
\]
The difference $f(u)$ has degree at most two. To compute $N_J$,
form the distinct images of $E(J)$ under all permutations of the
five positions and count those contained in the given graph. The verifier checks on all
$2^{10}$ graphs that the three Bernstein coefficients
$f(0),2f(1/4)-(f(0)+f(1/2))/2,f(1/2)$ are nonnegative. This suffices by
expanding in the basis $(1-2u)^2,4u(1-2u),(2u)^2$. For each addition,
$\mathbb E N_J/m_J=q\,\mathbb E N_I/m_I$, by deleting one leaf in a
uniform embedding. The new edge tests a fresh
input with conditional miss probability $q$ even when one endpoint
was already exposed. If both endpoints are new the same probability
holds by averaging. Thus the additions have expectation zero. Each
forest has expected count $m_F q^{|F|}$ by the same reasoning.
Their weighted sum is $H_5$ since the $u$-dependent change from
$1-10q+45q^2-95q^3+90q^4$ is $-15u q^3(1-2q)=-15q^4$. Since $N_{P_4}$ counts all three-edge
paths and each cycle has four deletions, $\E(N_{P_4}-4N_{C_4})=4U$.
We obtain
\begin{equation}\label{eq:C6}
 \rho+(T+4U)/24\le H_5.
\end{equation}

For even $r\ge4$ the paired law attains this bound. Equality for
a label law with uniform marginals implies $T=U=0$, so
Lemma~\ref{lem:paired} gives uniqueness up to relabeling.

\paragraph{Two labels.}
For $r=2$ without marginal restrictions, require only the four
consecutive tests. Each test uses the two different values of a single
label. If their probabilities are $a,1-a$, the averaging operator on
$L^2(w)$ annihilates functions of conditional mean zero and on normalized
class indicators is the off-diagonal matrix with entries $\sqrt{a(1-a)}$.
Its norm is at most $1/2$, also for a missing class. The fourfold product
between constant unit functions gives the upper bound $1/16$,
attained by the paired law.

\subsection{Arbitrary weights on powers of a permutation}
We now allow the weights to vary freely and require the labels to
be successive powers of one permutation. For $r=2,4,6$
we certify the optimum over all permutations $p$ in Section~\ref{sec:C2}
with arbitrary weights $w$ on the $r$ colors. For each permutation
form the homogeneous polynomial $H_5(r)\cdot(\sum_i w_i)^5-\rho(w)$, where
$H_5$ denotes the constant $H_5(r)$ and $\rho$ is the raw word sum.
A word is counted if and only if $X_j\ne p^{j-i-1}X_i$ for every $i<j$.
Sort weights in decreasing order, conjugating $p$ accordingly, and
substitute $w_i=\sum_{j=i}^r y_j$. The verifier checks all coefficients
are nonnegative after clearing denominators for all $2!+4!+6!$
permutations. In detail, initialize each coefficient of a
sorted monomial by its multinomial multiplicity times the numerator
of $H_5(r)$. Subtract the denominator once per accepted word with that
monomial. For $i=1,\ldots,r-1$ successively replace $w_i$ by
$y_i+w_{i+1}$ using the binomial theorem and put $w_r=y_r$.
Every $y_i^5$ coefficient for $i<r$ is positive. The
$y_r^5$ coefficient is zero precisely for fixed-point-free involutions.
This proves strictness off the uniform paired cases in this family.

\subsection{Local optimality in the full label simplex}
The preceding polynomial check controls changes of weight on the
paired support. To handle new atoms we compare their derivatives
with those of the paired atoms. For every possible inserted vector
and every insertion position the verifier counts successful
completions by four independent ordinary paired colors. The counts
below have denominator $r^4$. For each position retain all
ordered quadruples passing the six tests on the remaining positions.
Count those for which each label of the inserted vector avoids the
corresponding forbidden value in~\eqref{eq:label}. The last column is the largest value
off the support over all vectors and positions.

\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
$r$ & $H_5$ & support count & maximum off support \\
\midrule
2 & $1/16$ & 1 & 0 \\
4 & $31/256$ & 31 & 25 \\
6 & $29/144$ & 261 & 243 \\
\bottomrule
\end{tabular}
\end{center}

Let $g$ be the difference of the counts divided by $r^4$. Throughout
a total variation ball of radius $g/9$ around the paired law, each
conditional probability changes by at most $4g/9$, by coupling four
independent draws. The gradient is the sum of the five conditionals.
The advantage of any support atom in each conditional is
at least $g-8g/9>0$ throughout the ball. Thus moving off-support mass back to support increases density strictly.
One can stay in the ball by moving only to support deficits relative to
the paired law. Combined with the polynomial check this proves a strict
local maximum against arbitrary weighted, correlated perturbations.

\paragraph{A marginal neighborhood.} For $r=4,6$ the same upper bound holds
even if the sum $\eta$ of the four marginal total variation distances
from uniform is at most
\[
 \eta_0=g/[9(1+6r^3)] .
\]
Indeed assume $\rho\ge H_5$ and balance as in Section~\ref{sec:C6}, at cost at most $\eta$
in total variation. The balanced density is at least $H_5-5\eta$, hence
$T\le120\eta$, $\sum_C(r-Z_C)=r^4 U\le30r^4\eta$ for that law by \eqref{eq:C6}.
Each pair matrix has assignment deficit $\delta$ at most the loss of
each cycle in which it participates. Each of the six coordinate pairs
occurs at ten vertex-cycle incidences (five choices of vertex, two of
the fourth position). Thus $10\sum\delta\le4\sum_C(r-Z_C)$.
Choose a coordinate minimizing the sum of the three incident deficits,
at most half the total. Set the other three coordinates to their best
permutations of this coordinate. By the union bound the total variation
cost from the balanced law is at most $6r^3\eta$.
Indeed the disagreement probability for a chosen pair is its deficit
divided by $r$, and the three deficits sum to at most $6r^4\eta$.

The rounded law has bijective misses. A cycle contraction on $j$
vertices changes by at most $6jr^4\eta$ in this rounding, by replacing
the pair matrices one by one. Each difference has positive and negative
masses individually at most $6r^4\eta$, and entries of the other product
are in $[0,1]$. Thus for the rounded law the integer triangle contractions
are at most $(120r^3+18r^4)\eta_0<1$, and the integer four-cycle losses
are at most $54r^4\eta_0<1$. Lemma~\ref{lem:paired} forces the paired
law. The original law lies within $g/9$ of it, which proves uniqueness by the preceding local bound.
The radii are $1/147840$ for $r=4$ and $1/840456$ for $r=6$.
These neighborhood results concern label laws.
They do not settle the unrestricted densities at $r=4,6$ in
uniformity five.

\section{Exact parameters and standalone verifier}\label{sec:splines}
The local degree inequalities use piecewise quadratic functions.
Their second derivatives on the specified intervals, together with
the normalization at one and continuity of the first derivative,
determine them completely. We give these data
first, then distinguish the exhaustive checks from the algebraic
calculations and the tests on examples.

\subsection{Coefficients for the local inequalities}
The entries in row $j$ are $10^6 \Phi_j''/2$ on the 16 consecutive
intervals of Section~\ref{sec:B5}. The two halves of each table
use the same row numbering. Together with $\Phi_j(1)=\Phi'_j(1)=0$
and continuity of the first derivative, these integers specify
all functions used in~\eqref{eq:B6} and~\eqref{eq:B7}.

\medskip
\noindent\begin{minipage}{\linewidth}
\textbf{Case 0.} \quad $10^6(P,Q)=(370151,335849)$.
\begin{center}
\small
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
$j$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\
\midrule
0 & 100000 & 100000 & 25369 & 22402 & 11292 & 21707 & 100000 & 14105 \\
1 & 9644 & 100000 & 43728 & 26210 & 52994 & 27355 & 100000 & 56605 \\
2 & 0 & 100000 & 32376 & 44563 & 13840 & 34818 & 86411 & 22959 \\
3 & 21405 & 0 & 42838 & 73212 & 83459 & 0 & 88781 & 2432 \\
4 & 5166 & 42923 & 78468 & 70768 & 88540 & 0 & 0 & 71013 \\
5 & 8252 & 0 & 54614 & 72768 & 83810 & 0 & 54811 & 35892 \\
\midrule
$j$ & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\
\midrule
0 & 28453 & 19549 & 0 & 0 & 0 & 0 & 0 & 0 \\
1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
2 & 11899 & 38165 & 0 & 0 & 0 & 0 & 0 & 0 \\
3 & 21845 & 0 & 8941 & 1682 & 2131 & 0 & 0 & 0 \\
4 & 0 & 0 & 3367 & 3544 & 2261 & 0 & 0 & 0 \\
5 & 0 & 0 & 0 & 14989 & 0 & 7050 & 0 & 0 \\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}\par
\medskip
\noindent\begin{minipage}{\linewidth}
\textbf{Case 1.} \quad $10^6(P,Q)=(351556,334444)$.
\begin{center}
\small
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
$j$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\
\midrule
0 & 101000 & 101000 & 48678 & 27273 & 8353 & 30758 & 58917 & 43338 \\
1 & 0 & 101000 & 38350 & 43594 & 17063 & 63741 & 101000 & 29828 \\
2 & 5271 & 101000 & 40905 & 28412 & 48654 & 11755 & 90454 & 33886 \\
3 & 8956 & 21105 & 36873 & 68496 & 89761 & 0 & 83200 & 0 \\
4 & 5143 & 74427 & 42809 & 61552 & 101000 & 0 & 76041 & 1616 \\
5 & 12512 & 3284 & 48888 & 69780 & 85926 & 0 & 41616 & 44529 \\
\midrule
$j$ & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\
\midrule
0 & 30479 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
1 & 0 & 18839 & 0 & 0 & 0 & 0 & 0 & 0 \\
2 & 15854 & 9986 & 0 & 0 & 0 & 0 & 0 & 0 \\
3 & 27737 & 0 & 4841 & 0 & 5037 & 0 & 0 & 0 \\
4 & 27405 & 0 & 5068 & 2040 & 0 & 0 & 0 & 0 \\
5 & 0 & 4873 & 5578 & 0 & 0 & 0 & 0 & 0 \\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}

\subsection{Running the verifier}\label{sec:checks}
The standalone verifier (\texttt{verify.sh} and the eleven Python
modules) is archived in the public companion repository
\href{https://github.com/Tchotchke/math-companions/tree/main/parity-cubic-stars}{github.com/Tchotchke/math-companions}
under the directory \texttt{parity-cubic-stars}.
Run \texttt{./verify.sh} with Python~3.9 or later. The launcher
changes to its own directory and starts Python in isolated mode
with site packages and bytecode writing disabled. The verifier
requires assertions, scans all eleven shipped Python syntax trees for
floating-point or complex literals, and uses only integers and fractions
from the standard library. It calls no solver. We distinguish three
kinds of checks.

\paragraph{(i) Exhaustive certificates.}
For Theorem~\ref{thm:C}, \texttt{quartic.py} covers all $64$
failed-test patterns, \texttt{mean.py} checks both mean polytopes,
and \texttt{boxes.py} checks the $64$ central forms and $107{,}311$
boxes of Section~\ref{sec:B6}. The subdivisions certify inequalities
on whole boxes. For Proposition~\ref{prop:balanced},
\texttt{extensions.py} checks all $216$ permutation triples at $r=3$
and $100{,}800$ at $r=5$ using one $p$ per cycle type and all $u,v$.
Simultaneous conjugation preserves the tests.

In Appendix~\ref{app:small}, \texttt{small.py} enumerates the
$216$ and $13{,}824$ matching triples and certifies the resulting
quartics on the weight simplices. The three-color census in
\texttt{census.py} counts $37{,}738$ bad palettes on named colors,
including the empty one, and bounds the maximal forms.
For five positions \texttt{general.py} checks all $3{,}072$ Bernstein
coefficients, all $746$ weighted permutation cases at $r=2,4,6$,
the inserted label vectors and the neighborhood radii.

\paragraph{(ii) Exact algebraic identities and inequalities.}
The polynomial checks in \texttt{general.py} compare the Stirling
expansion to the generating-function recurrence.
\texttt{palette.py} verifies the comparison in Section~\ref{sec:open}.
The trace words, cubic identities, rooted forest polynomials and
gap expansions are checked by \texttt{odd.py}. For the gap identities
the degrees in $s$ and $1-x$ are at most three each, so five distinct
integers in each variable suffice. The normalization, tangent formulas,
order-$20$ obstruction and the elementary estimates from $54$ are
checked by \texttt{quartic.py}.

The module \texttt{extensions.py} verifies the uniform-marginal
expansion, the two strictness margins and the AM--GM slack at $23$.
It checks the numerical bounds in Sections~\ref{sec:effective}
through~\ref{sec:A8}, including the reciprocal-expansion list estimates,
the two transversals at scale $q/50$, the direct quartic and diagonal
estimate, the original-matrix two-row exclusion and the final variation.
After dividing out positive powers of $q$, the error bounds increase
with $q$. The checks use $q=10^{-8}$ directly in exact rational
arithmetic (with $\sqrt q=10^{-4}$). The finite comparisons certify the
constants; the reductions to those comparisons are proved in the text.

\paragraph{(iii) Examples and consistency tests.}
The $986$ comparisons in \texttt{palette.py} use direct face colorings
and the two digraph conventions. In \texttt{hall.py} the $36$
weighted digraphs are examples, with clock probabilities computed
by summing over all orders. The small graph, word and contraction
tests in \texttt{general.py} illustrate the general counting arguments.
The coupled mixtures and mixed rows in \texttt{odd.py} test the
stability argument on examples. This module also computes full and
truncated gradients for all $5{,}056$ tags in both orientations
combined at $r=5,7,9,11$. It expands the three incident bits by
inclusion-exclusion, compares polynomials at the critical root by
divisibility, and uses rational bisection for strict signs.
These finite orders test the derivative formulas. Optimality at those
orders does not follow from the tests.

\end{document}